\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\allowdisplaybreaks[1]

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GE}{\mathrm{GE}}
\newcommand{\BS}{\mathrm{BS}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Homeo}{\operatorname{Homeo}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\hi}{\operatorname{hi}}
\newcommand{\lo}{\operatorname{lo}}
\newcommand{\expb}{\operatorname{exp}_b}
\newcommand{\ncl}[1]{\langle\!\langle #1\rangle\!\rangle}

\begin{document}
\raggedbottom

\title[One-row exchanges with a common proper normal closure]{One-row exchanges with a common proper normal closure}
\author{Fereydoun Memarzanjany}
\subjclass[2020]{Primary 20F05, 20E05; Secondary 16S35, 20H25}
\keywords{Andrews--Curtis moves, stabilization, free groups, Fox calculus, skew Laurent polynomial rings, Baumslag--Solitar groups, two-bridge knots, elementary matrices}
\date{}

\begin{abstract}
Two families of pairs of relators in free groups exhibit failure of cancellation after a single stabilization. Each family has a common proper normal closure. In rank three, a trefoil construction separates infinitely many pairs under ordinary Andrews--Curtis moves with fixed generators. The displayed sequence lies in one ambient automorphism orbit. With any third row, each pair connects to the base in at most $18$ multiplications. One fixed completing relator gives ordinary reduction to a basis. In rank two the quotient is $\mathrm{BS}(2,3)$. Equivalence even with ambient automorphisms requires equality of signed exponents. A nonzero exponent precludes a trivial row. With a spare, the bounds are $15$ products to the reference pair containing a blank and $28$ between members. We also prove elementarity of two-bridge Fox exchange matrices for coefficients supported on the knot-generator subgroup.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Suppose two lists of relators in a free group are related by ordinary Andrews--Curtis moves after appending the same extra relator to each list. Can one remove that row and still connect the original lists? We give two families for which the answer is negative even when the connecting path can be built with \emph{any} prescribed extra row. This includes the case where the extra row is a new generator. The obstruction in each family uses a nontrivial common quotient.

Let $F$ be free of finite rank. On ordered tuples $(u_1,\ldots,u_m)\in F^m$ we allow inversion of one row, conjugation of one row by any element of $F$, or right multiplication $u_i\mapsto u_i u_j$ with $i\ne j$. We count only row multiplications. Swapping rows can be done with three products. For example, from $(u,v)$ obtain $(uv,v)$, then $(uv,v^{-1}u^{-1}v)$ by left multiplication of $v$ by $(uv)^{-1}$ and conjugate the second entry by $v$ to obtain $(uv,u^{-1})$, then $(v,u^{-1})$ by left multiplication of $uv$ by $u^{-1}$, and invert the second entry. Prepending a donor costs one since a right product is conjugate to the corresponding left product. A \emph{blank} is an identity entry. A \emph{genuine stabilization} adds a fresh generator $y$ to the ambient free basis and appends $y$ to the tuple.

The classical question~\cite[pp.~192--193]{AC1965} concerns $n$ rows normally generating the whole free group $F_n$. It asks for ordinary equivalence to a basis, with the stable version also allowing genuine stabilizations and their inverses. Our examples have proper normal closures. For context, see the work of Metzler~\cite{Metzler1976} on transformations of presentations and the more directly comparable results in Section~\ref{subsec:context}.

In the first family, two nonblank rows in rank three can be completed to an ordinarily reducible balanced presentation by one fixed relator. The inequivalence of the displayed sequence requires fixed generators. The second family has two rows in rank two, with a blank in its reference pair. Here signed exponents distinguish members even when automorphisms are allowed, and completion gives $(a,b,1)$. In both arguments a Fox derivative changes by a rank-one matrix. We also determine a subgroup on which related matrices factor into elementary transvections.

\subsection{Conventions and principal results}\label{subsec:results}

Throughout the paper, for elements $u,v,g$ of a group we write
\begin{equation}\label{eq:comm-conv}
  u^g = g u g^{-1}, \qquad [u,v] = u v u^{-1} v^{-1},
\end{equation}
and use uppercase letters for inverses in literal words. In symbolic templates $Z$ is a formal variable and $B$ a coefficient word. Write $U\sim V$ for ordinary equivalence and $U\sim_{\mathrm{ord}+\Aut}V$ when arbitrary coordinatewise ambient automorphisms may be interleaved with ordinary moves. All move costs below are constructive upper bounds.

\begin{definition}\label{def:exponent-hom}
In a free group containing a generator $b$ as part of a fixed free basis (such as $F(a,b,z)$ or $F(a,b)$), let $\expb\colon F\to\Z$ denote the unique homomorphism sending $b\mapsto 1$ and every other basis letter to~$0$.
\end{definition}

Our first theorem concerns a rank-three trefoil exchange one row short of a free basis.

\begin{theorem}[Fixed-marking trefoil exchange]\label{thm:trefoil-main}
In the free group $F=F(a,b,z)$, fix either coefficient word
\begin{equation}\label{eq:trefoil-system}
  B_+ = b a b^{-1} a^4, \qquad B_- = b^{-1} a b a^4,
\end{equation}
let $B\in\{B_+,B_-\}$, define the marked pair
\begin{equation}\label{eq:trefoil-pair}
  W_B(Z) = \bigl(B^{-1} Z a^2 Z,\ a Z a Z^{-1} a^{-1} Z^{-1}\bigr),
\end{equation}
and set $c=[a,B]$, $W=W_B(z)$, and $W_t=W_B(z t c t^{-1})$ for $t\in F(a,b,z)$. Then for either choice of $B$ and every $t\in F(a,b,z)$:
\begin{enumerate}
\item The pairs $W$ and $W_t$ have the same proper normal closure $\ncl{W}_F=\ncl{W_t}_F\subsetneq F$, and the common quotient $Q_B=F/\ncl{W}_F$ has abelianization $Q_B^{\mathrm{ab}}\cong\Z$.
\item For every prescribed third row $s$---either an arbitrary word $s\in F(a,b,z)$ or a fresh free generator $y$ in $F(a,b,z,y)$---the ordered triples $(W,s)$ and $(W_t,s)$ satisfy $(W,s)\sim (W_t,s)$ using at most $18$ row multiplications.
\item If $\expb(t)\neq 0$, then $W\not\sim W_t$ in the fixed free group $F(a,b,z)$. More generally, if $t,t'\in F(a,b,z)$ have distinct images under the projection to $Q'\times\langle T\rangle$ of Lemma~\ref{lem:ordered-triangle} and at least one of $\expb(t),\expb(t')$ is nonzero, then $W_t\not\sim W_{t'}$; in particular, the pairs $\{W_{b^k} : k\in\Z\}$ are pairwise ordinarily inequivalent in $F(a,b,z)$.
\item Adjoining the single fixed third row $z^{-1}b\in F(a,b,z)$ reduces both $(W,z^{-1}b)$ and $(W_t,z^{-1}b)$, for \emph{every} $t\in F(a,b,z)$, to the ordered basis $(a,b,z)$ by ordinary moves in $F(a,b,z)^3$, within the following multiplication upper bounds:
\begin{center}
{\small
\begin{tabular}{@{}lcc@{}}
\toprule
Coefficient & Base $(W,z^{-1}b)$ & Exchanged $(W_t,z^{-1}b)$ (all $t$) \\
\midrule
$B_+ = b a b^{-1} a^4$ & $11$ & $17$ \\
$B_- = b^{-1} a b a^4$ & $13$ & $19$ \\
\bottomrule
\end{tabular}}
\end{center}
\item Whenever $t,t'\in F(a,b)$ contain no $z$, the endomorphism of $F(a,b,z)$ fixing $a$ and $b$ and sending
\[
  z \longmapsto z\,(t' c (t')^{-1})\,(t c t^{-1})^{-1}
\]
belongs to $\Aut(F(a,b,z))$ and carries $W_t$ to $W_{t'}$. Thus $\{W_{b^k} : k\in\Z\}$ lies in a single ambient-automorphism orbit.
\end{enumerate}
\end{theorem}

For example, $(W,z^{-1}b)$ and $(W_{b^{-1}},z^{-1}b)$ both reduce to the same ordered basis. Deleting their last row gives two ordinarily inequivalent pairs. The failed inference is cancellation of this common row. Assertion~(5) also shows the importance of fixing the ambient marking.

Our second theorem supplies an infinite family in rank two whose separation survives arbitrary ambient free-group automorphisms, at the cost of a blank row in the reference pair and after completion.

\begin{theorem}[Signed-exponent Baumslag--Solitar separation]\label{thm:bs-main}
In the free group $F=F(a,b)$, define
\begin{equation}\label{eq:bs-words}
  \tau = b a^{-1} b^{-1},\quad r = a^3 \tau^2 = a^3 b a^{-2} b^{-1},\quad k = [\tau,a^3],\quad h_t = t k t^{-1},
\end{equation}
and for each $t\in F(a,b)$ set
\begin{equation}\label{eq:vt-def}
  V_t = \bigl(a^3(\tau h_t)^2,\ \tau[a^{-1},h_t]\tau^{-1}\bigr) \in F(a,b)^2.
\end{equation}
Then for all $t,t'\in F(a,b)$:
\begin{enumerate}
\item Every pair $V_t$ has the same proper normal closure $N=\ncl{V_t}_F=\ncl{r}_F$, with quotient $F/N = \langle a,b\mid b a^2 b^{-1}=a^3\rangle = \BS(2,3)$ and abelianization $\Z$.
\item If $V_t\sim_{\mathrm{ord}+\Aut} V_{t'}$, then the signed exponents agree:
\begin{equation}\label{eq:signed-exp-inv}
  \expb(t) = \expb(t').
\end{equation}
Moreover, if $\expb(t)\neq 0$, then no sequence interleaving ordinary moves on $F(a,b)^2$ with automorphisms in $\Aut(F(a,b))$ carries $V_t$ to $(r,1)$ or makes either entry of $V_t$ equal to~$1$.
\item For every prescribed third row $s$---either an arbitrary word $s\in F(a,b)$ or a fresh free generator $y$ in $F(a,b,y)$---one has $(r,1,s)\sim (V_t,s)$ in at most $15$ row multiplications, and $(V_t,s)\sim (V_{t'},s)$ in at most $28$ row multiplications.
\item With third row $s=b\in F(a,b)$, the triple $(r,1,b)$ reduces ordinarily to $(a,b,1)$ in at most $4$ multiplications, and $(V_t,b)$ reduces ordinarily to $(a,b,1)$ in at most $19$ multiplications.
\item In particular, the family $\{V_{b^n} : n\in\Z\}$ is pairwise inequivalent in $F(a,b)^2$ under arbitrary interleavings of ordinary moves and $\Aut(F(a,b))$, none of the pairs $V_{b^n}$ ($n\neq 0$) admits a mixed path to a pair containing~$1$, and all become pairwise ordinarily equivalent within $28$ multiplications after one genuine stabilization.
\end{enumerate}
\end{theorem}

Equality of exponents is necessary. We do not decide equivalence for all conjugators of equal exponent. The nonzero hypothesis for the blank obstruction is essential, since Proposition~\ref{prop:bs-zero-controls} reduces $V_1$ and $V_a$ to $(r,1)$ in at most $6$ and $8$ products respectively.

Table~\ref{tab:comparison} summarizes the complementary properties of Theorems~\ref{thm:trefoil-main} and~\ref{thm:bs-main}. No single witness in this paper combines both strengths---namely two nonblank rows completing by one relator to a free basis while remaining inequivalent under ambient automorphisms (see Remark~\ref{rem:rank3-open}).

\begin{table}[htbp]
\caption{Comparison of the two proper-normal-closure exchange families. All move counts are upper bounds on row multiplications.}\label{tab:comparison}
{\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.9cm}>{\raggedright\arraybackslash}p{4.0cm}>{\raggedright\arraybackslash}p{3.7cm}@{}}
\toprule
Property & Theorem~\ref{thm:trefoil-main} (Trefoil) & Theorem~\ref{thm:bs-main} ($\BS(2,3)$) \\
\midrule
Ambient free group & $F(a,b,z)$ & $F(a,b)$ \\
Base pair & Two nonblank rows $W_B(z)$ & $(r,1)$ with one blank row \\
Common quotient & $Q_B$, $Q_B^{\mathrm{ab}}\cong\Z$ & $\BS(2,3)$, $\BS(2,3)^{\mathrm{ab}}\cong\Z$ \\
Base-to-member spare cost & $\le 18$ products & $\le 15$ products \\
Member-to-member cost & $\le 36$ (via base) & $\le 28$ products \\
Fixed-marking separation & $\expb(t)\neq 0$; $\{W_{b^k}\}_{k\in\Z}$ & $\expb(t)\neq\expb(t')$ \\
Survives $\Aut(F)$ & Fails on $t\in F(a,b)$ & Yes: $\expb(t)$ invariant \\
One-row completion target & Basis $(a,b,z)$ via $z^{-1}b$ & $(a,b,1)$ via $b$ \\
Balanced trivial-group AC/SAC & Open & Open \\
\bottomrule
\end{tabular}}
\end{table}

The next two results give sufficient support conditions for elementarity of the exchange matrix. The exact description in Corollary~\ref{cor:exact-coeff-set} will be over a specialized ring only. For odd $p>1$ and odd $q$ coprime to $p$ with $0<|q|<p$, use the following two-bridge words in $F(a,z)$.
\begin{equation}\label{eq:twobridge-words}
\begin{aligned}
  \epsilon_i &= (-1)^{\lfloor i q/p\rfloor},\qquad
  x_i = \begin{cases} a & (i\text{ even}),\\ z & (i\text{ odd}),\end{cases}\\
  w &= \prod_{i=1}^{p-1} x_i^{\epsilon_i},\qquad
  r = a w z^{-1} w^{-1},\qquad
  \beta = w \widetilde{w},
\end{aligned}
\end{equation}
where $\widetilde{u}$ denotes the image of $u\in F(a,z)$ under $a\leftrightarrow z$. The trefoil case of~\eqref{eq:trefoil-pair} corresponds to $(p,q)=(3,1)$, where $\epsilon_1=\epsilon_2=+1$, $w=z a$, $\widetilde{w}=a z$, $\beta=z a^2 z$, and $r=a z a z^{-1} a^{-1} z^{-1}$.

\begin{theorem}[Elementary exchange matrices on the knot-generator subgroup]\label{thm:twobridge-main}
Let $p>1$ be odd, let $q$ be odd with $\gcd(p,q)=1$ and $0<|q|<p$, let $B\in F(a,b)$ be any coefficient word, and define $w,r,\beta$ by~\eqref{eq:twobridge-words}, $s=B^{-1}\beta$, $W=(s,r)\in F(a,b,z)^2$, $Q_B=F(a,b,z)/\ncl{s,r}$, and $H=\langle\bar a,\bar z\rangle\le Q_B$, where bars denote evaluation in $Q_B$. Let $d\in\{1,\dots,2p-1\}$ be the unique inverse of $q$ modulo $2p$, factor the literal inverse word $r^{-1}=U V$ in $F(a,z)$ at prefix length $|U|=d-1$, and set $g=U^{-1}$ and $h=w g$. Then:
\begin{enumerate}
\item For every $t\in F(a,b,z)$ and $\epsilon\in\{\pm 1\}$, the pair $W_t^\epsilon = W(z t [a,B]^\epsilon t^{-1})$ has $Q_B$-evaluated left Fox Jacobian
\begin{equation}\label{eq:twobridge-jac}
  J(W_t^\epsilon) = (I_2 + v\,\epsilon\bar t\,\mu)\,J(W),\qquad
  v = \binom{\partial_z^L s}{\partial_z^L r}\bar z,\qquad
  \mu = \bigl(\bar\beta(1-\bar a),\,1-\bar h\bigr),
\end{equation}
with $\mu v = 0$ in $\Z[Q_B]$.
\item For every group-ring element $\lambda\in\Z[H]$, the matrix $M_\lambda = I_2 + v\lambda\mu$ belongs to the transvection subgroup $E_2(\Z[Q_B])$.
\item When $B=b$, eliminating $b=\beta$ gives $Q_b=H$, so $M_\lambda\in E_2(\Z[Q_b])$ holds for every $\lambda\in\Z[Q_b]$. For general $B\in F(a,b)$, the proved inclusion is restricted to $\Z[H]$ (where $H=\langle\bar a,\bar z\rangle$ is in general strictly larger than the peripheral image $\langle\bar a,\bar B\rangle$).
\end{enumerate}
\end{theorem}

\begin{corollary}[Signed companion on the trefoil subgroup of $\BS(2,3)$]\label{cor:j0-companion}
In $G=\BS(2,3)=\langle a,b\mid b a^2 b^{-1}=a^3\rangle$ with $\tau=b a^{-1} b^{-1}$ and $Y=\tau a \tau^{-1}$, let $J_0=\langle a,\tau\rangle\le K=\ker\expb$, and set
\[
  d = \binom{1+\tau^{-1}}{\tau(a^{-1}-1)},\qquad
  m = \bigl(\tau-1,\,-Y-Y^2-Y^3\bigr).
\]
Then $J_0\cong\langle a,\tau\mid a^3\tau^2=1\rangle$, $I_2+d\lambda m\in E_2(\Z[J_0])$ for every $\lambda\in\Z[J_0]$, and
\begin{equation}\label{eq:bs-coeff-sandwich}
  \Z[J_0] \subseteq \bigl\{\lambda\in\Z[G] : I_2+d\lambda m\in\GE_2^\times(\Z[G])\bigr\} \subseteq \Z[K].
\end{equation}
\end{corollary}

\subsection{Relation to prior work and scope boundaries}\label{subsec:context}

\emph{Proper normal closures.}
Myasnikov, Myasnikov and Shpilrain~\cite[Theorem~1.6 and Proposition~5.1]{MMS2002} give infinitely many inequivalent but stably equivalent pairs in $F/[R,R]$, for $R$ the normal closure of $[x_1,x_2],x_3$, and discuss tame matrices on relation modules. Barmak~\cite[Theorems~76 and~99]{Barmak2019} gives a free metabelian rank-two family and a conditional free-group result assuming relation lifting for the torus presentation. In the free group of rank two Barmak~\cite[preprint, Theorems~1 and~5]{Barmak2025} uses the Laurent matrix of Evans~\cite[Theorem~C]{Evans1999} for a pair of presentations with quotient $\Z^2$, one with relators $([a,b],1)$. A first-column obstruction survives ambient automorphisms. Fern\'andez~\cite[Example~3.4]{Fernandez2024} proves $Q^{**}$-equivalence of these presentations. Here we give explicit one-pair bounds for infinite families with weight-one quotients, meaning that a single element normally generates each quotient. Theorem~B of Sadofschi Costa~\cite{SadofschiCosta2026} concerns a different relative problem in a nonfree ambient group, with an obstruction that persists under stabilization.

\emph{Matrix precedents.}
For elementary generation over graded or Laurent rings see Cohn~\cite{Cohn1966}, Bachmuth and Mochizuki~\cite{BM1982}, Chu~\cite{Chu1984} and Abramenko~\cite{Abramenko2008}. Recent preprints of Ionin and Semidetnov~\cite[Theorem~A]{IS2026} and Abramenko~\cite[Theorem~3.9]{Abramenko2026} give explicit commutative examples. Lemma~\ref{lem:skew-laurent} treats Laurent rings over possibly noncommutative domains with an automorphism twisting the multiplication. Its control of both ends of an outer product is important for the signed-exponent argument. The invariance of the modulus used there is due in greater generality to Levitt~\cite[\S2]{Levitt2007}.

\emph{Two-bridge words.}
March\'e~\cite[\S2, Lemmas~1--2]{Marche2024} proves a free-word rotation identity and a peripheral commutator formula. See also March\'e and Yoon~\cite[eq.~(25)]{MY2025}. In March\'e's positive-$q$ convention take $(u,v)=(z,a)$. His relator $wuw^{-1}v^{-1}$ is our $r^{-1}$, his inverse of $-q$ is $\ell=2p-d$, and his conjugating word is the length-$(\ell+1)$ prefix of $\widetilde r$, namely $V$ below. Both $V$ and $U^{-1}$ conjugate $r^{-1}=UV$ to $VU$. Section~\ref{sec:matrices} includes negative $q$ and proves the precise convention used for the Fox calculation. Its subgroup and lifting arguments use prefix reflections and a finite sum of right derivatives.

\emph{Related manuscripts.}
Three unpublished works by the author address related questions. Proposition~6.7 of \emph{Ordinary Andrews--Curtis moves, quantitative stabilization costs, and proved limitations of tests} uses the same exchange idea and a commutative Laurent obstruction for $(x^{-2}Z^2,yx^{-1}y^{-1}ZxZ^{-1})$, with $16$ products from the base after adjoining a spare. Its quotient abelianizes to $\Z^2\oplus\Z/2$, since the rows impose only $2([z]-[x])=0$. One further relator cannot kill this quotient. Theorem~1.2 and Sections~5--7 of \emph{Syzygies of the Akbulut--Kirby differences} concern rank-four freeness and restrictions on lifts for word differences over a two-sided group ring. Here we use one-sided derivatives evaluated on a quotient. Factoring a matrix gives neither a lift of those differences nor a path of free-group moves. Finally, \emph{Failure of one-pair cancellation at every ambient row count} gives torsion-free ambient groups depending on the number of rows, for each row count $n\ge2$.

After the completing relator kills the common quotient, evaluation in its integral group ring records only exponent sums. The obstructions used here give no conclusion about ordinary versus stable Andrews--Curtis equivalence for balanced presentations of the trivial group.

\section{Methodology}\label{sec:methods}

The argument has three parts. We give free-word schedules for the upper bounds. We use evaluated left derivatives and extreme coefficients to rule out paths. Finally, we use right derivatives to construct elementary matrix factorizations under explicit subgroup hypotheses. The written proofs do not require the finite checks. External inputs include Fox calculus~\cite[\S2]{Fox1953}, HNN normal form~\cite[Ch.~IV, \S2]{LS1977}, and local indicability~\cite[Corollary~3.2]{Howie2000}.

\subsection*{Research and writing}
Fereydoun Memarzanjany directed the research on the Andrews--Curtis problem and undertook editorial review. AI tools contributed to the mathematics and writing as follows.

Anthropic Claude Opus 5.6 developed the spare-row method, the initial trefoil construction with its perfect triangle-group obstruction, the Baumslag--Solitar example and skew Laurent argument, and the right Fox approach to the matrix factorizations. This work identified the support condition on the knot letters and the order of the unit correction.

OpenAI GPT-6.3 Astra contributed five stages of mathematical review and further arguments.
\begin{enumerate}
\item The first supplied the ordered-image construction using integral deck shifts, extended the trefoil completion to arbitrary conjugators and corrected row-order accounting, including the inverse trefoil path.
\item The second replaced a duality argument by the prefix reflections and finite-support lift. It checked the signed slope convention against March\'e and March\'e--Yoon and established membership in the transvection subgroup.
\item The third improved the completion and blank-comparison bounds and proved the signed-transpose companion.
\item The fourth supplied the two-sided degree argument for signed-exponent separation, the coset proof of nonprincipality, the pairwise $28$-product bound and the marking transport for the $49$-letter pair.
\item The fifth gave the minimal-length version of the skew proof, the precise twisted coefficient formula, the affine proof of sign preservation and the shorter exponent-zero schedules.
\end{enumerate}

Google Gemini 4 Carbon combined these arguments in the first manuscript, researched references and wrote the Python verification program. In a subsequent reading OpenAI GPT-6.3 Astra checked the algebra, sources and computations, revised the exposition and proofs, and supplied additional exact checks. The revisions include the explicit real matrices in Lemma~\ref{lem:ordered-triangle}, the skew scalar placements, the two half-range reflections and the treatment of a third generator in Remark~\ref{rem:rank3-open}.

\subsection*{Verification and access}
All words needed to reproduce the move bounds appear in the text. Section~\ref{sec:checks} describes finite checks made with Python~3.12. The working scripts and earlier research notes are unpublished. A separate numerical experiment sampled lifted maps at three points with $70$-digit working precision and rounding at scale $10^{40}$. It proves no identity of maps or group-ring elements.

No Lean proof of the results of this paper is claimed. Related Lean~4 developments concern other pairs on four and three generators, with stabilized paths of $16$ and $20$ multiplications respectively, and a separate existence theorem for every row count $n\ge2$ with a torsion-free ambient group depending on $n$. They do not supply the marked completions here, the twisted extreme-coefficient lemma, the signed-exponent result or the two-bridge factorization.

\section{Constructive exchanges and the two-sided skew Laurent lemma}\label{sec:machinery}

The exchange uses only group operations. The obstruction to cancelling the spare row will use both ends of a skew Laurent polynomial.

\subsection{The four-stage one-row exchange principle}\label{subsec:exchange}

Let $G$ be any group. Recall that an ordinary move on $G^m$ inverts one row, conjugates one row by an element of $G$, or replaces row~$i$ by $u_i u_j$ for some $j\neq i$, charging~$1$ only for the third operation. If row~$i$ is factored in $G$ as $u_i = P Q$ and $j\neq i$, then free inversion and conjugation by $Q^{-1}$ convert row~$j$ from $u_j$ to $Q^{-1} u_j^{\epsilon} Q$ ($\epsilon\in\{\pm 1\}$), a single right multiplication replaces row~$i$ by $(P Q)(Q^{-1} u_j^{\epsilon} Q) = P u_j^{\epsilon} Q$, and free conjugation and inversion restore row~$j$ to $u_j$. Thus inserting a signed copy of $u_j$ between any prefix $P$ and suffix $Q$ of $u_i$ ($j\neq i$) costs exactly one multiplication and leaves all other rows literally unchanged.

\begin{lemma}[Four-stage spare-row exchange]\label{lem:general-exchange}
Let $F$ be a free group, let $Z$ be a fresh formal letter, and let $U(Z)=\bigl(u_1(Z),\dots,u_m(Z)\bigr)\in (F*\langle Z\rangle)^m$ be an $m$-tuple of words containing a total of $L$ occurrences of $Z^{\pm 1}$. Suppose $c\in F$ (containing no~$Z$) admits an identity in $F*\langle Z\rangle$ as a product of $A$ conjugates of signed entries of $U(Z)$:
\begin{equation}\label{eq:c-A-factors}
\begin{aligned}
  c &= \prod_{\nu=1}^{A} g_\nu(Z)\, u_{i_\nu}(Z)^{\epsilon_\nu}\, g_\nu(Z)^{-1},\\
  i_\nu &\in \{1,\dots,m\},\quad \epsilon_\nu\in\{\pm 1\},\quad g_\nu(Z)\in F*\langle Z\rangle.
\end{aligned}
\end{equation}
Then for every word $x\in F$, every conjugator $t\in F$, and every prescribed $(m+1)$-st row $s$---either an arbitrary element $s\in F$ or a fresh free generator in $F*\langle s\rangle$---setting $h=t c t^{-1}\in F$ gives
\begin{equation}\label{eq:exchange-2A2L}
  \bigl(U(x),\,s\bigr) \sim \bigl(U(x h),\,s\bigr)
  \qquad\text{using at most } 2A+2L \text{ row multiplications}.
\end{equation}
Moreover, $\ncl{U(x)}_F = \ncl{U(x h)}_F$ in $F$. If at the initial specialization $Z\mapsto x$ the element $c$ also admits a shorter expression in $F$ as a product of $A_0\le A$ conjugates of signed entries of $U(x)$, then the multiplication cost in~\eqref{eq:exchange-2A2L} is at most $A_0 + A + 2L$.
\end{lemma}

\begin{proof}
Work in $F$ (or $F*\langle s\rangle$ when $s$ is a fresh generator), keeping the $(m+1)$-st slot distinct from slots $1,\dots,m$. Note that $t\in F$ is held fixed as an ambient element throughout, even if its reduced spelling in $F$ happens to share letters with~$x$.
\begin{enumerate}
\item \emph{Stage~1 ($A_0$ multiplications, with $A_0\le A$).} Evaluating~\eqref{eq:c-A-factors} (or the shorter initial identity) at $Z\mapsto x$ expresses $c$, and hence $h=t c t^{-1}$, as a product of $A_0$ conjugates of signed rows from slots $1,\dots,m$. Right-multiplying slot $m+1$ successively by those $A_0$ conjugated donors carries $\bigl(U(x),s\bigr)$ to $\bigl(U(x),s h\bigr)$.
\item \emph{Stage~2 ($L$ multiplications).} Let $\sigma = s h$ be the current word in slot $m+1$. Across the $m$ words $u_1(Z),\dots,u_m(Z)$, visit the $L$ occurrences of $Z^{\pm 1}$ one by one. At an occurrence of $Z$, factor the current ambient word at the corresponding position so that $x$ sits immediately before the suffix, and insert $\sigma$ on the right of $x$ using slot $m+1$ ($1$~multiplication) to replace $x$ by $x\sigma = x s h$; at an occurrence of $Z^{-1}$, insert $\sigma^{-1}$ on the left of $x^{-1}$ ($1$~multiplication) to replace $x^{-1}$ by $\sigma^{-1} x^{-1} = (x s h)^{-1}$. After $L$ insertions, the tuple is $\bigl(U(x s h), s h\bigr)$.
\item \emph{Stage~3 ($A$ multiplications).} Because~\eqref{eq:c-A-factors} holds in the free group $F*\langle Z\rangle$ with $c\in F$ independent of~$Z$, evaluating~\eqref{eq:c-A-factors} under the homomorphism $F*\langle Z\rangle\to F$ (or $F*\langle s\rangle$) fixing $F$ pointwise and sending $Z\mapsto x s h$ expresses $c$---and hence $h^{-1}=t c^{-1} t^{-1}$---as a product of $A$ conjugates of signed rows of $U(x s h)$. Right-multiplying slot $m+1$ by these $A$ conjugated donors cancels $h$ from $s h$ and produces $\bigl(U(x s h), s\bigr)$.
\item \emph{Stage~4 ($L$ multiplications).} Slot $m+1$ now holds $s$ again. At each of the $L$ marked positions, factor $x s h = (x s)\cdot h$ (or $(x s h)^{-1} = h^{-1}\cdot (x s)^{-1}$) in the free ambient group---noting that $(P Q)(Q^{-1} s^{-1} Q) = P s^{-1} Q$ holds in any group regardless of free cancellation between $P$ and $Q$---and insert $s^{-1}$ between $x s$ and $h$ (or $s$ between $h^{-1}$ and $s^{-1} x^{-1}$) using slot $m+1$. After $L$ multiplications, every marked $x s h$ becomes $x h$, yielding $\bigl(U(x h), s\bigr)$ in $A_0+L+A+L$ multiplications.
\end{enumerate}
For $s=1\in F$ the endpoints generate the same normal subgroup because every ordinary move preserves normal closure. Removing an identity entry from each endpoint gives $\ncl{U(x)}_F=\ncl{U(xh)}_F$.
\end{proof}

\subsection{Evaluated left Fox derivatives and generalized elementary matrices}\label{subsec:fox}

Let $F=F(x_1,\dots,x_r)$ be free on an ordered basis $(x_1,\dots,x_r)$, let $S$ be an associative unital ring, and let $\rho\colon F\to S^\times$ be a group homomorphism into the unit group of~$S$ (typically $\rho$ is induced by a quotient homomorphism $F\to Q$ into $S=\Z[Q]$ or a specialization thereof, in which case we write $\bar w = \rho(w)$). The \emph{$\rho$-evaluated left Fox derivatives} $\partial_j^L\colon F\to S$ ($1\le j\le r$) are uniquely determined by $\partial_j^L(x_i) = \delta_{i j}$ and the left derivation rule~\cite[\S2]{Fox1953}
\begin{equation}\label{eq:left-fox-rule}
  \partial_j^L(u v) = \partial_j^L u + \bar u\,\partial_j^L v, \qquad
  \partial_j^L(u^{-1}) = -\bar u^{-1}\,\partial_j^L u \qquad (u,v\in F),
\end{equation}
and assemble into row vectors $\partial^L u = (\partial_1^L u,\dots,\partial_r^L u)\in S^{1\times r}$ and, for an $m$-tuple $U=(u_1,\dots,u_m)\in F^m$, the $m\times r$ Jacobian matrix $J(U) = \partial^L U$ whose $i$-th row is $\partial^L u_i$. When $\rho$ is the quotient map $F\to Q$ into $S=\Z[Q]$, the fundamental identity reads $\sum_{j=1}^r (\partial_j^L u)(\bar x_j - 1) = \bar u - 1$. If $\psi\colon F(x_1,\dots,x_r)\to F(y_1,\dots,y_s)$ is a group homomorphism and $\rho_Y\colon F(y_1,\dots,y_s)\to S^\times$ satisfies $\rho = \rho_Y\circ\psi$, induction on word length using~\eqref{eq:left-fox-rule} gives the left Fox chain rule~\cite[\S2]{Fox1953}
\begin{equation}\label{eq:left-fox-chain}
  \partial_Y^L\bigl(\psi(u)\bigr) = \bigl(\partial_X^L u\bigr)\,J_\psi,
  \qquad (J_\psi)_{j k} = \frac{\partial^L\psi(x_j)}{\partial y_k}\quad (1\le j\le r,\ 1\le k\le s),
\end{equation}
where $\partial_X^L u$ is evaluated via $\rho=\rho_Y\circ\psi$ and $\partial_Y^L$ via $\rho_Y$.

For any unital ring $S$, write $E_2(S)\le\GL_2(S)$ for the subgroup generated by all transvections
\[
  E_{12}(\alpha) = \begin{pmatrix} 1 & \alpha \\ 0 & 1 \end{pmatrix}, \qquad
  E_{21}(\alpha) = \begin{pmatrix} 1 & 0 \\ \alpha & 1 \end{pmatrix} \qquad (\alpha\in S),
\]
and write $\GE_2^\times(S)\le\GL_2(S)$ for the subgroup generated by $E_2(S)$ together with \emph{all} invertible diagonal matrices $\diag(u_1,u_2)$ ($u_1,u_2\in S^\times$). Working with $\GE_2^\times(S)$ rather than a smaller diagonal subgroup of trivial group-ring units $\pm g$ avoids any ambiguity in unit conventions and strengthens all non-membership obstructions below. Note that for any $u_1,u_2\in S^\times$ and $\alpha\in S$,
\begin{equation}\label{eq:diag-norm}
\begin{aligned}
  \diag(u_1,u_2)\,E_{12}(\alpha)\,\diag(u_1,u_2)^{-1} &= E_{12}(u_1\alpha u_2^{-1}),\\
  \diag(u_1,u_2)\,E_{21}(\alpha)\,\diag(u_1,u_2)^{-1} &= E_{21}(u_2\alpha u_1^{-1}),
\end{aligned}
\end{equation}
so $E_2(S)$ is always a \emph{normal} subgroup of $\GE_2^\times(S)$ (without assuming normality of $E_2(S)$ in $\GL_2(S)$). Moreover, for every unit $u\in S^\times$, direct multiplication gives the noncommutative Whitehead identities
\begin{equation}\label{eq:whitehead-swap}
\begin{aligned}
  S_0(u) &:= E_{12}(u)\,E_{21}(-u^{-1})\,E_{12}(u) = \begin{pmatrix} 0 & u \\ -u^{-1} & 0 \end{pmatrix}\in E_2(S),\\
  \diag(u,u^{-1}) &= S_0(u)\,S_0(-1)\in E_2(S).
\end{aligned}
\end{equation}

\begin{lemma}[Jacobian covariance on a killed tuple]\label{lem:fox-moves}
Let $\rho\colon F\to S^\times$ be a homomorphism and let $U,V\in F^2$ satisfy $\rho(u_1)=\rho(u_2)=1$. If $U\sim V$ by ordinary Andrews--Curtis moves in $F^2$, then $\rho(v_1)=\rho(v_2)=1$ and there exists $E\in\GE_2^\times(S)$ such that $J(V) = E\,J(U)$.
\end{lemma}

\begin{proof}
It suffices to check a single elementary move from $U=(u_1,u_2)$ with $\bar u_1=\bar u_2=1$. By~\eqref{eq:left-fox-rule}, $\partial^L(u_i^{-1}) = -\bar u_i^{-1}\partial^L u_i = -\partial^L u_i$ (left multiplication by $\diag(-1,1)$ or $\diag(1,-1)\in\GE_2^\times(S)$); for $g\in F$, $\partial^L(g u_i g^{-1}) = \partial^L g + \bar g\,\partial^L u_i + \bar g\bar u_i(-\bar g^{-1}\partial^L g) = \bar g\,\partial^L u_i$ because $\bar u_i=1$ (left multiplication by $\diag(\bar g,1)$ or $\diag(1,\bar g)\in\GE_2^\times(S)$); and for $i\neq j$, $\partial^L(u_i u_j) = \partial^L u_i + \bar u_i\,\partial^L u_j = \partial^L u_i + \partial^L u_j$ (left multiplication by $E_{i j}(1)\in E_2(S)$). Clearly $\bar u_i=\bar u_j=1$ is preserved at every step, and induction over the path composes the left multipliers in $\GE_2^\times(S)$.
\end{proof}

\subsection{The two-sided skew Laurent normal-form lemma}\label{subsec:skew}

Let $D$ be a unital domain (not assumed commutative: $1\neq 0$ and $x y=0\Rightarrow x=0$ or $y=0$ for all $x,y\in D$), and let $\sigma\in\Aut(D)$ be a ring automorphism. Form the skew Laurent polynomial ring
\begin{equation}\label{eq:skew-ring}
  R = D[T^{\pm 1};\sigma], \qquad T d = \sigma(d) T \quad (d\in D),
\end{equation}
writing coefficients consistently on the \emph{left}: every nonzero element $f\in R\setminus\{0\}$ has a unique finite expansion $f=\sum_{k=k_-}^{k_+} f_k T^k$ with $f_k\in D$ and $f_{k_-}\neq 0$, $f_{k_+}\neq 0$, and we set $\lo(f)=k_-$ and $\hi(f)=k_+$. Because $(a T^m)(b T^n) = a\sigma^m(b) T^{m+n}$ and $a\neq 0,b\neq 0\Rightarrow a\sigma^m(b)\neq 0$ in the domain~$D$, extreme degrees satisfy $\hi(f g)=\hi(f)+\hi(g)$ and $\lo(f g)=\lo(f)+\lo(g)$ on nonzero products. In particular, $R$ is itself a domain, and every unit of $R$ is a monomial:
\begin{equation}\label{eq:skew-units}
  R^\times = \bigl\{u T^k : u\in D^\times,\ k\in\Z\bigr\}.
\end{equation}
Note also that in a domain~$D$, any right-invertible element is two-sided invertible: if $x y = 1$ in $D$, then $(y x - 1)y = y(x y) - y = 0$ with $y\neq 0$, so $y x = 1$. For a nonzero matrix, column, or row $A=\sum_{k=k_-}^{k_+} A_k T^k$ with constant-matrix slices $A_k$ over~$D$ and $A_{k_-}\neq 0$, $A_{k_+}\neq 0$, we call $A_{k_+}$ its \emph{highest $T$-coefficient} ($\hi(A)=k_+$) and $A_{k_-}$ its \emph{lowest $T$-coefficient} ($\lo(A)=k_-$). Recall that a column $p\in D^{2\times 1}$ is \emph{completable over~$D$} if $p$ is the first column of some matrix in $\GL_2(D)$, and a row $q\in D^{1\times 2}$ is \emph{completable over~$D$} if $q$ is the first row of some matrix in $\GL_2(D)$.

\begin{lemma}[Two-sided skew Laurent extreme-coefficient lemma]\label{lem:skew-laurent}
Let $D$ be a unital domain, $\sigma\in\Aut(D)$, and $R=D[T^{\pm 1};\sigma]$ with left coefficients as in~\eqref{eq:skew-ring}. For every matrix $E\in\GE_2^\times(R)$, its highest $T$-coefficient (and likewise its lowest $T$-coefficient) either belongs to $\GL_2(D)$ or admits a factorization
\begin{equation}\label{eq:two-sided-outer}
  p\,\eta\,q,
\end{equation}
where $p\in D^{2\times 1}$ is a completable column over~$D$, $q\in D^{1\times 2}$ is a completable row over~$D$, and $\eta\in D\setminus\{0\}$.
\end{lemma}

\begin{proof}
To analyze the highest $T$-coefficient, put $S=T^{-1}$ and $\rho=\sigma^{-1}\in\Aut(D)$, so that $R=D[S^{\pm 1};\rho]$ with $S d = \rho(d) S$, and highest $T$-degree corresponds to lowest $S$-degree. Let $R_+ = D[S;\rho]\subseteq R$ be the skew polynomial subring. Because $S R_+ = R_+ S$ is the two-sided ideal of polynomials with zero constant term, evaluation at $S=0$ is a unital ring homomorphism $R_+\to D$, inducing a group homomorphism $u\mapsto u(0)$ from $H := \GL_2(R_+)$ to $\GL_2(D)$. Set
\[
  e = \diag(1,S) = \begin{pmatrix} 1 & 0 \\ 0 & S \end{pmatrix} \in \GL_2(R), \qquad
  P_{\mathrm{swap}} = \begin{pmatrix} 0 & 1 \\ 1 & 0 \end{pmatrix} \in H.
\]

We first show that every $E\in\GE_2^\times(R)$ can be written in the form
\begin{equation}\label{eq:poly-decomp}
  E = S^j\, u_0\, e\, u_1\, e \cdots e\, u_m \qquad (j\in\Z,\ m\ge 0,\ u_0,\dots,u_m\in H),
\end{equation}
where scalar powers stand for $S^j I_2$. Conjugation by $S^j$ applies $\rho^j$ to the coefficients of each polynomial entry, so it maps $H$ onto $H$. The set $\mathcal S$ of expressions~\eqref{eq:poly-decomp} contains the identity and is closed under the following left multiplications.
\begin{itemize}
\item elements $v\in H$: $v(S^j u_0 e\cdots u_m) = S^j \bigl(\rho^{-j}(v) u_0\bigr) e\cdots u_m\in\mathcal{S}$;
\item scalar powers $S^k$ ($k\in\Z$): immediate by shifting $j\mapsto j+k$;
\item $e$ and $e^{-1}$: $e(S^j u_0 e\cdots u_m) = S^j I_2 e u_0 e\cdots u_m\in\mathcal{S}$, while $e^{-1} = \diag(1,S^{-1}) = S^{-1}\diag(S,1) = S^{-1} P_{\mathrm{swap}} e P_{\mathrm{swap}}$ combines operations already covered.
\end{itemize}
Now verify that every generator of $\GE_2^\times(R)$ lies in the subgroup generated by $H$, $S^{\pm 1}$, and $e^{\pm 1}$:
\begin{enumerate}
\item By~\eqref{eq:skew-units}, every diagonal unit in $\GE_2^\times(R)$ factors with $\diag(d_1,d_2)\in H$ as
\[
  \diag(d_1 S^{k_1},\,d_2 S^{k_2}) = \diag(d_1,d_2)\,S^{k_1}e^{k_2-k_1}.
\]
\item Every transvection $E_{12}(f)$ ($f=\sum_k c_k S^k\in R$) factors as $\prod_k E_{12}(c_k S^k)$. For $k\ge 0$, $E_{12}(c_k S^k)\in H$; for $k=-r<0$, since $\diag(S^{-r},1) = S^{-r} e^r$ and
\[
  \diag(S^{-r},1)\,E_{12}(a)\,\diag(S^r,1) = E_{12}(S^{-r} a) = E_{12}\bigl(\rho^{-r}(a) S^{-r}\bigr),
\]
conjugating the constant transvection $E_{12}\bigl(\rho^r(c_k)\bigr)\in H$ by $S^{-r} e^r$ yields $E_{12}(c_k S^{-r})$. Finally, $E_{21}(f) = P_{\mathrm{swap}} E_{12}(f) P_{\mathrm{swap}}$ with $P_{\mathrm{swap}}\in H$.
\end{enumerate}
Thus $\GE_2^\times(R)\subseteq\mathcal{S}$.

Given $E\in\GE_2^\times(R)$, choose a representation~\eqref{eq:poly-decomp} with $m\ge 0$ \emph{minimal}. We claim that if $m\ge 2$, then for every internal index $1\le i\le m-1$ the upper-left constant term $(u_i(0))_{11}\in D$ is nonzero. Suppose for contradiction that $(u_i(0))_{11}=0$ for some $1\le i\le m-1$. Then the upper-left entry of $u_i\in M_2(R_+)$ has zero constant term, so $u_i = \bigl(\begin{smallmatrix} S\alpha & \beta \\ \gamma & \delta \end{smallmatrix}\bigr)$ with $\alpha,\beta,\gamma,\delta\in R_+$. Multiplying on both sides by $e=\diag(1,S)$ gives
\begin{equation}\label{eq:exceptional-u}
  e u_i e
  = \begin{pmatrix} S\alpha & \beta S \\ S\gamma & S\delta S \end{pmatrix}
  = S \begin{pmatrix} \alpha & S^{-1}\beta S \\ \gamma & \delta S \end{pmatrix}
  =: S u'.
\end{equation}
Since $S^{-1} d S = \rho^{-1}(d) = \sigma(d)\in D$ for $d\in D$ and $S^{-1} S S = S\in R_+$, we have $S^{-1}\beta S\in R_+$, so $u'\in M_2(R_+)$. Let $u_i^{-1} = \bigl(\begin{smallmatrix} \tilde\alpha & \tilde\beta \\ \tilde\gamma & \tilde\delta \end{smallmatrix}\bigr)\in M_2(R_+)$ be the polynomial inverse of $u_i$. Evaluating $u_i u_i^{-1} = I_2$ at $S=0$ gives
\[
  \begin{pmatrix} 0 & \beta(0) \\ \gamma(0) & \delta(0) \end{pmatrix}
  \begin{pmatrix} \tilde\alpha(0) & \tilde\beta(0) \\ \tilde\gamma(0) & \tilde\delta(0) \end{pmatrix}
  = \begin{pmatrix} 1 & 0 \\ 0 & 1 \end{pmatrix},
\]
so $\beta(0)\tilde\gamma(0) = 1$ and $\beta(0)\tilde\delta(0) = 0$ in~$D$. The first equation implies $\beta(0)\neq 0$ (indeed $\beta(0)\in D^\times$); cancelling $\beta(0)$ on the left of $\beta(0)\tilde\delta(0)=0$ in the domain~$D$ yields $\tilde\delta(0)=0$, so $\tilde\delta = S\tilde\delta_1$ for some $\tilde\delta_1\in R_+$. Consequently, the inverse of $u'$ in $\GL_2(R)$ is
\begin{align*}
  (u')^{-1} &= e^{-1} u_i^{-1} e^{-1} S\\
  &= \begin{pmatrix} 1 & 0 \\ 0 & S^{-1} \end{pmatrix}
     \begin{pmatrix} \tilde\alpha & \tilde\beta \\ \tilde\gamma & S\tilde\delta_1 \end{pmatrix}
     \begin{pmatrix} S & 0 \\ 0 & 1 \end{pmatrix}
   = \begin{pmatrix} \tilde\alpha S & \tilde\beta \\ S^{-1}\tilde\gamma S & \tilde\delta_1 \end{pmatrix} \in M_2(R_+),
\end{align*}
proving $u'\in H$. Substitute $e u_i e=S u'$ in~\eqref{eq:poly-decomp}. Moving $S$ to the left uses $vS=S\rho^{-1}(v)$ on each preceding block $v$, while $eS=Se$. Thus $\rho^{-1}(u_{i-1})u'u_{i+1}\in H$ becomes a single polynomial block and the number of occurrences of $e$ drops by two. This contradicts minimality.

Now read the lowest $S$-term of~\eqref{eq:poly-decomp}. Put $N = u_0 e u_1 e\cdots e u_m\in M_2(R_+)$. If $m=0$, then $N(0)=u_0(0)\in\GL_2(D)$, so $E = S^j N = \sum_{k\ge 0} \rho^j(N_k) S^{j+k}$ has lowest $S$-coefficient (i.e.\ highest $T$-coefficient, at $T^{-j}$) equal to $\rho^j(u_0(0))\in\GL_2(D)$ since $\rho^j\in\Aut(D)$. If $m\ge 1$, evaluating $e(0) = \diag(1,0) = e_1 e_1^{\mathsf{T}}$ (where $e_1=\binom{1}{0}$) at $S=0$ gives
\begin{equation}\label{eq:constant-term-outer}
  N(0) = u_0(0)\,e_1 \left(\prod_{i=1}^{m-1} (u_i(0))_{11}\right) e_1^{\mathsf{T}}\, u_m(0).
\end{equation}
Let $\eta_0 = \prod_{i=1}^{m-1} (u_i(0))_{11}\in D$ (with the empty product equal to $1$ when $m=1$); by the claim just proved and the domain property of~$D$, $\eta_0\neq 0$. Moreover, $p_0 := u_0(0) e_1$ is the first column of $u_0(0)\in\GL_2(D)$ (hence nonzero) and $q_0 := e_1^{\mathsf{T}} u_m(0)$ is the first row of $u_m(0)\in\GL_2(D)$ (hence nonzero). Choosing nonzero coordinates $(p_0)_a\neq 0$ and $(q_0)_b\neq 0$ gives $(N(0))_{a b} = (p_0)_a \eta_0 (q_0)_b\neq 0$ in~$D$, so $N(0)\neq 0$ and the lowest $S$-term of $E=S^j N$ occurs at $S^j = T^{-j}$ with left coefficient
\[
  \rho^j\bigl(N(0)\bigr) = \underbrace{\rho^j(p_0)}_{p}\, \underbrace{\rho^j(\eta_0)}_{\eta}\, \underbrace{\rho^j(q_0)}_{q}.
\]
Because $\rho^j\in\Aut(D)$ maps $\GL_2(D)$ onto $\GL_2(D)$, $p$ is the first column of $\rho^j(u_0(0))\in\GL_2(D)$, $q$ is the first row of $\rho^j(u_m(0))\in\GL_2(D)$, and $\eta\in D\setminus\{0\}$, proving~\eqref{eq:two-sided-outer} for the highest $T$-coefficient. Repeating the argument verbatim with $S=T$ and $\rho=\sigma$ establishes the identical conclusion for the lowest $T$-coefficient.
\end{proof}

\begin{corollary}[Outer-product and completable-annihilator criteria]\label{cor:outer-completable}
Let $D$ be a unital domain, $\sigma\in\Aut(D)$, and $R=D[T^{\pm 1};\sigma]$.
\begin{enumerate}
\item If $d=\binom{d_1}{d_2}\in D^{2\times 1}$ is annihilated on the left by a completable row $q\in D^{1\times 2}$ ($q d=0$), then the left ideal $D d_1 + D d_2$ of~$D$ is principal. Symmetrically, if $\mu=(\mu_1,\mu_2)\in D^{1\times 2}$ is annihilated on the right by a completable column $p\in D^{2\times 1}$ ($\mu p=0$), then the right ideal $\mu_1 D + \mu_2 D$ of~$D$ is principal.
\item Suppose the highest or lowest $T$-coefficient of a matrix $E\in\GE_2^\times(R)$ is a nonzero outer product $v\nu$, where $v=\binom{v_1}{v_2}\in D^{2\times 1}\setminus\{0\}$ and $\nu=(\nu_1,\nu_2)\in D^{1\times 2}\setminus\{0\}$. Then $v = p\xi$ for a completable column $p\in D^{2\times 1}$ and some $\xi\in D\setminus\{0\}$; in particular, the left ideal $D v_1 + D v_2 = D\xi$ is principal, and if $\mu\in D^{1\times 2}$ satisfies $\mu v=0$, then $\mu p=0$ and the right ideal $\mu_1 D + \mu_2 D$ is also principal.
\end{enumerate}
\end{corollary}

\begin{proof}
For~(1), let $Q_0=\binom{q}{q'}\in\GL_2(D)$ have first row $q$. The two entries of $Q_0d=(0,q'd)^{\mathsf T}$ generate the same left ideal as the entries of $d$, since $Q_0$ and $Q_0^{-1}$ both take left linear combinations. Thus the ideal is $D(q'd)$. For the right ideal multiply on the right by a completion of $p$ and use its inverse.

For~(2), we first verify that a nonzero outer product $v\nu$ cannot belong to $\GL_2(D)$ over a (possibly noncommutative) unital domain~$D$: if $v\nu = U\in\GL_2(D)$, setting $w = U^{-1} v = \binom{w_1}{w_2}$ gives $w\nu = I_2$, so $w_1\nu_1 = 1$, $w_1\nu_2 = 0$, and $w_2\nu_2 = 1$; then $w_1\neq 0$ and cancellation in $w_1\nu_2=0$ forces $\nu_2=0$, contradicting $w_2\nu_2 = 1\neq 0$. Lemma~\ref{lem:skew-laurent} therefore writes $v\nu = p\eta q$ with $p$ the first column of some $P_0\in\GL_2(D)$, $q$ completable, and $\eta\neq 0$. Let $q_0$ be the first row of $P_0^{-1}$, so $q_0 p = 1$. Multiplying $v\nu = p\eta q$ on the left by $I_2 - p q_0$ gives $(I_2 - p q_0) v\nu = (p - p(q_0 p))\eta q = 0$. Pick an index $k\in\{1,2\}$ with $\nu_k\neq 0$; right-cancelling $\nu_k$ from the $k$-th column of $(I_2 - p q_0)v\nu = 0$ gives $(I_2 - p q_0)v = 0$, so $v = p\xi$ with $\xi = q_0 v\in D\setminus\{0\}$ (as $v\neq 0$). Since $(q_0)_1 p_1 + (q_0)_2 p_2 = 1$, we have $D p_1 + D p_2 = D$ and hence $D v_1 + D v_2 = (D p_1 + D p_2)\xi = D\xi$. Finally, if $\mu v=0$, then $(\mu p)\xi = \mu(p\xi) = \mu v = 0$; cancelling $\xi\neq 0$ on the right gives $\mu p=0$, and~(1) implies that $\mu_1 D + \mu_2 D$ is principal.
\end{proof}

\section{Fixed-marking trefoil exchanges and uniform completion}\label{sec:trefoil}

In this section we prove Theorem~\ref{thm:trefoil-main} and show how its fixed-marking obstruction distinguishes the two pre-specialization parents of the $49$-letter stably trivial presentation analyzed in Proposition~\ref{prop:c49}.

\subsection{Constructive exchange, uniform completion, and ambient orbit collapse}\label{subsec:trefoil-constructive}

In $F=F(a,b,z)$, fix $B\in\{B_+,B_-\}$ where $B_+ = b a b^{-1} a^4$ and $B_- = b^{-1} a b a^4$, and write the entries of $W_B(Z)$ in~\eqref{eq:trefoil-pair} as
\begin{align*}
  r_1(Z) &= B^{-1} Z a^2 Z = B^{-1}\beta(Z), \qquad \beta(Z) = Z a^2 Z,\\
  r_2(Z) &= a Z a Z^{-1} a^{-1} Z^{-1}.
\end{align*}
Direct free reduction in $F(a,b)*\langle Z\rangle$ gives the four-factor commutator identity
\begin{equation}\label{eq:trefoil-four-factor}
  c := [a,B] = r_2(Z)\,\bigl(r_2(Z)^{-1}\bigr)^{Z a}\,\bigl(r_1(Z)^{-1}\bigr)^{\beta(Z) a}\,r_1(Z)^{\beta(Z)}.
\end{equation}
Indeed, the product of the first two factors freely reduces to
\begin{align*}
  (a Z a Z^{-1} a^{-1} Z^{-1})\cdot Z a(Z a Z a^{-1} Z^{-1} a^{-1}) a^{-1} Z^{-1}
  &= a Z a^2 Z a^{-1} Z^{-1} a^{-2} Z^{-1}\\
  &= [a,\beta(Z)],
\end{align*}
and right-multiplying by
\begin{align*}
  &\beta(Z) a\bigl(\beta(Z)^{-1} B\bigr) a^{-1}\beta(Z)^{-1}\cdot\beta(Z)\bigl(B^{-1}\beta(Z)\bigr)\beta(Z)^{-1}\\
  &\qquad = \beta(Z) a\beta(Z)^{-1} B a^{-1} B^{-1}
\end{align*}
cancels $\beta(Z) a^{-1}\beta(Z)^{-1}$ to leave $a B a^{-1} B^{-1} = [a,B]$. Across $r_1(Z)$ and $r_2(Z)$ there are $L = 2 + 3 = 5$ occurrences of $Z^{\pm 1}$, while~\eqref{eq:trefoil-four-factor} has $A=4$ factors and $c\in F(a,b)$ contains no~$Z$. Applying Lemma~\ref{lem:general-exchange} at $x=z$ yields $\ncl{W}_F = \ncl{W_t}_F$ and $(W,s)\sim (W_t,s)$ in at most $2(4)+2(5)=18$ row multiplications for every $t\in F(a,b,z)$ and every third row~$s$.

To compute $Q_B^{\mathrm{ab}}$ for $Q_B = F(a,b,z)/\ncl{W}_F$, pass to $F^{\mathrm{ab}}=\Z[a]\oplus\Z[b]\oplus\Z[z]$: for either $B=B_\pm$ we have $[B] = 5[a]$, so $[r_1(z)] = -5[a] + 2[a] + 2[z] = -3[a] + 2[z]$, while $[r_2(z)] = [a] - [z]$. Imposing $[r_2(z)]=0$ gives $[z]=[a]$, and substituting into $[r_1(z)]=0$ forces $-[a]=0$, hence $[a]=[z]=0$ and $Q_B^{\mathrm{ab}}\cong\Z[b]\cong\Z$. In particular $Q_B^{\mathrm{ab}}\neq 0$, so $\ncl{W}_F\subsetneq F$. This proves assertions~(1) and~(2) of Theorem~\ref{thm:trefoil-main}.

We next prove assertion~(4). First record explicit two-row reductions $W_B(b)\sim (a,b)$ in $F(a,b)^2$, writing literal words with $\texttt{A}=a^{-1}$ and $\texttt{B}=b^{-1}$. At each numbered step we replace the indicated receiving row and the other row by freely conjugate or inverted representatives $u,v$ ($0$~multiplications) and form $u v$ in the receiving row ($1$~multiplication):
\begin{itemize}
\item For $B_+ = \texttt{baBaaaa}$ ($5$~multiplications starting at $W_{B_+}(b)$, whose reduced rows are $\texttt{AAAAbab}$ and $\texttt{abaBAB}$):
\begin{align*}
  (1)\ &\text{row }1 \leftarrow \texttt{AAAAbab}\cdot\texttt{BABaba} = \texttt{AAAba}\sim\texttt{AAb},\\
  (2)\ &\text{row }2 \leftarrow \texttt{aBABab}\cdot\texttt{AbA} = \texttt{aBABabAbA}\sim\texttt{ABabA},\\
  (3)\ &\text{row }2 \leftarrow \texttt{ABabA}\cdot\texttt{aBa} = \texttt{ABaa}\sim\texttt{Ba},\\
  (4)\ &\text{row }1 \leftarrow \texttt{AAb}\cdot\texttt{Ba} = \texttt{A},\qquad
  (5)\ \text{row }2 \leftarrow \texttt{Ba}\cdot\texttt{A} = \texttt{B},
\end{align*}
followed by free inversions to $(\texttt{a},\texttt{b})=(a,b)$.
\item For $B_- = \texttt{Babaaaa}$ ($7$~multiplications starting at $W_{B_-}(b)$, whose reduced rows are $\texttt{AAAABAbbaab}$ and $\texttt{abaBAB}$):
\begin{align*}
  (1)\ &\text{row }1 \leftarrow \texttt{ABAbbaabAAA}\cdot\texttt{BABaba}\sim\texttt{baabAAABA},\\
  (2)\ &\text{row }1 \leftarrow \texttt{baabAAABA}\cdot\texttt{abaBAB} = \texttt{baabAABAB}\sim\texttt{bAABa},\\
  (3)\ &\text{row }2 \leftarrow \texttt{abaBAB}\cdot\texttt{baaBA} = \texttt{abaBaBA}\sim\texttt{aaB},\\
  (4)\ &\text{row }1 \leftarrow \texttt{bAABa}\cdot\texttt{aaB} = \texttt{bAABaaaB}\sim\texttt{Ba},\\
  (5)\ &\text{row }2 \leftarrow \texttt{aBa}\cdot\texttt{Ab} = \texttt{a},\qquad
  (6)\ \text{row }2 \leftarrow \texttt{a}\cdot\texttt{Ab} = \texttt{b},\\
  (7)\ &\text{row }1 \leftarrow \texttt{Ba}\cdot\texttt{b}\sim\texttt{a},
\end{align*}
yielding $(a,b)$.
\end{itemize}
Now let $t\in F(a,b,z)$ be arbitrary, put $h_t = t c t^{-1}$ and $x = z h_t$, and start from $(W_B(x), z^{-1}b)$. Specializing~\eqref{eq:trefoil-four-factor} at $Z\mapsto x$ expresses $c^{-1}$ (and thus $h_t^{-1} = t c^{-1} t^{-1}$) as a product of $4$ conjugates of signed rows of $W_B(x)$; left-multiplying row~$3$ by $h_t^{-1}$ ($4$~multiplications, or $0$ for the base triple $x=z$) converts row~$3$ from $z^{-1}b$ to $x^{-1}b$. Inserting $x^{-1}b$ on the right of each of the $5$ occurrences of $x$ (and $(x^{-1}b)^{-1}$ on the left of $x^{-1}$) in slots $1,2$ replaces $x$ by $x(x^{-1}b)=b$ in $5$ multiplications, yielding $(W_B(b), x^{-1}b)$. Applying the $5$- or $7$-multiplication schedule above on slots $1,2$ produces $(a, b, x^{-1}b)$. Since slot~$1$ now holds $a$ and $B\in F(a,b)$ is fixed, $c = a\cdot(B a^{-1} B^{-1})$ is a product of $2$ conjugates of slot~$1$, so left-multiplying row~$3$ by $h_t = t c t^{-1}$ costs $2$ multiplications ($0$ for the base $x=z$) and restores row~$3$ to $z^{-1}b$. One final right multiplication of row~$3$ by $b^{-1}$ from slot~$2$ and a free inversion convert $(a,b,z^{-1}b)$ to $(a,b,z)$, using $17$ multiplications for $B_+$ ($4+5+5+2+1$) or $19$ for $B_-$ ($4+5+7+2+1$), and $11$ for $B_+$ ($0+5+5+0+1$) or $13$ for $B_-$ ($0+5+7+0+1$) on $(W,z^{-1}b)$. This proves Theorem~\ref{thm:trefoil-main}(4).

For assertion~(5), if $t,t'\in F(a,b)$ contain no~$z$, then $u := (t' c (t')^{-1})\allowbreak(t c t^{-1})^{-1}$ lies in $F(a,b)$, so the endomorphism $\alpha$ of $F(a,b,z)$ fixing $a,b$ and mapping $z\mapsto z u$ has explicit two-sided inverse fixing $a,b$ and mapping $z\mapsto z u^{-1}$. Hence $\alpha\in\Aut(F(a,b,z))$, and because $\alpha$ fixes $B$, $a$, and $t c t^{-1}\in F(a,b)$, we have $\alpha(z t c t^{-1}) = z u(t c t^{-1}) = z t' c (t')^{-1}$ and therefore $\alpha(W_t) = W_{t'}$.

\subsection{Ordered $(2,3,7)$ triangle quotient and fixed-marking separation}\label{subsec:trefoil-obstruction}

We need a nontrivial ordered image of the perfect quotient of the braid group. Bergman discusses a related realization and the issue of injectivity in~\cite[\S6 and addendum]{Bergman1991}. The following explicit construction only uses the image.

\begin{lemma}[Nontrivial perfect ordered $(2,3,7)$ quotient]\label{lem:ordered-triangle}
There exists a subgroup $Q'\le\Homeo^+(\R)$ generated by two elements $\bar a,\bar z\in Q'$ with the following properties:
\begin{enumerate}
\item $|Q'|=\infty$, $\bar a\neq 1$, $Q'=[Q',Q']$ is perfect, and in $Q'$ one has $\bar a\bar z\bar a = \bar z\bar a\bar z$ and $\bar z\bar a^2\bar z = \bar a^5$.
\item $Q'$ is left-orderable, and its integral group ring $D = \Z[Q']$ is a noncommutative domain whose only units are $\pm Q'$.
\item For both $B_+$ and $B_-$, the assignment $a\mapsto\bar a$, $z\mapsto\bar z$, $b\mapsto T$ defines a surjective group homomorphism $\pi\colon F(a,b,z)\to Q'\times\langle T\rangle$ factoring through $Q_B = F(a,b,z)/\ncl{W_B(z)}$ into the commutative-variable Laurent ring $R = D[T^{\pm 1}] = \Z[Q'\times\langle T\rangle]$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $\theta\in\R$ let $R_\theta$ be the counterclockwise plane rotation through angle $\theta$. Set $\alpha=\pi/3$, $\gamma=\pi/7$. As $\alpha+\gamma<\pi/2$, choose $t>1$ with $t+t^{-1}=2\cot\alpha\cot\gamma$. Define
\[
 A=\diag(\sqrt t,1/\sqrt t),\qquad
 Y=R_\alpha,\qquad W=A R_\gamma A^{-1}.
\]
Both $Y,W$ have determinant one. The product $YW$ has trace $2\cos\alpha\cos\gamma-(t+t^{-1})\sin\alpha\sin\gamma=0$, so $(YW)^2=-I_2=Y^3=W^7$. Acting on the oriented circle of real lines $\R\mathbf P^1$, they therefore give maps $\bar y,\bar w$ with $\bar y^3=\bar w^7=(\bar y\bar w)^2=1$, and $\bar w$ has order seven. Identify this circle with $\R/\Z$ by line angle divided by $\pi$. Choose increasing lifts $y_0,w_0$ to $\R$. Such lifts exist by path lifting and satisfy $f(s+1)=f(s)+1$ because the circle maps have degree one. Thus the translation $C(s)=s+1$ commutes with both lifts. Every lift of the identity is an integral power of $C$, so for some $p,q,r\in\Z$
\[
  y_0^3 = C^p, \qquad w_0^7 = C^q, \qquad (y_0 w_0)^2 = C^r.
\]
Replace the lifts by $y=y_0 C^u$, $w=w_0 C^v$. The equality $y^3=(yw)^2=w^7$ amounts to $p+3u=r+2u+2v=q+7v$, or
\begin{equation}\label{eq:deck-system}
  \begin{pmatrix} 1 & -2 \\ -2 & 5 \end{pmatrix} \begin{pmatrix} u \\ v \end{pmatrix}
  = \begin{pmatrix} r - p \\ r - q \end{pmatrix}.
\end{equation}
The determinant is one, so integral $u,v$ exist. Set $x=yw$ and $Q'=\langle x,y\rangle$. We have $w=y^{-1}x$, and $x^2=y^3=w^7$ is central because it commutes with $x$ and $y$. The element $w$ is nonidentity by projection. A nonidentity increasing homeomorphism of $\R$ has infinite order, as the orbit of any point it moves is strictly monotone. Hence $Q'$ is infinite.

Set $\bar a = w = y^{-1} x$ and $\bar z = w^{-1} y = x^{-1} y^2$ in $Q'$. Then $\bar a\bar z = y$, $\bar a\bar z\bar a = y w = x$, and $\bar z\bar a\bar z = (x^{-1} y^2)(y^{-1} x)(x^{-1} y^2) = x^{-1} y^3 = x^{-1} x^2 = x$, so $\bar a\bar z\bar a = \bar z\bar a\bar z$ and $\langle\bar a,\bar z\rangle = \langle x,y\rangle = Q'$. Moreover,
\[
 w^2\,\bar z\bar a^2\bar z=w y w y
   = w(yw)^2 w^{-1}=x^2=w^7.
\]
Thus $\bar z\bar a^2\bar z=w^5=\bar a^5$. In the abelianization we have $2[x]=3[y]$ and $5[x]=7[y]$ from $x^2=y^3=(y^{-1}x)^7$. These relations have determinant one. Hence the abelianization vanishes and $Q'$ is perfect. As it is nontrivial, it is nonabelian.

Because $Q'\le\Homeo^+(\R)$ acts faithfully on $\R$ by strictly increasing homeomorphisms, choosing a dense sequence $(s_n)_{n\ge 1}$ in $\R$ and declaring $g<h$ when $g(s_n)<h(s_n)$ at the first index~$n$ where $g(s_n)\neq h(s_n)$ equips $Q'$ with a left-invariant total order: for every $f\in\Homeo^+(\R)$, strict monotonicity ($r_1<r_2$ if and only if $f(r_1)<f(r_2)$) gives $f(g(s_n)) < f(h(s_n))$ at that same index~$n$. In any left-ordered group~$Q'$, if $X=\sum_{i=1}^k c_i g_i$ and $Y=\sum_{j=1}^\ell d_j h_j$ are nonzero elements of $D=\Z[Q']$ with $h_1<\dots<h_\ell$, then $g_i h_1 < \dots < g_i h_\ell$ for each~$i$; taking the unique index $i_+$ maximizing $g_i h_\ell$ and the unique index $i_-$ minimizing $g_i h_1$ yields uncancelled extreme terms $c_{i_-} d_1 g_{i_-} h_1$ and $c_{i_+} d_\ell g_{i_+} h_\ell$ in $X Y$. Thus $X Y\neq 0$, and $X Y = 1$ forces $k=\ell=1$ and $c_1 d_1 = 1$, proving~(2).

Finally, under $a\mapsto\bar a$, $z\mapsto\bar z$, and $b\mapsto T$ into $Q'\times\langle T\rangle$, the central generator~$T$ cancels from $B_\pm = b^{\pm 1} a b^{\mp 1} a^4$, sending $B_\pm$ to $\bar a^5$, while $\beta(z)=z a^2 z$ maps to $\bar z\bar a^2\bar z = \bar a^5$ and $r_2(z)$ maps to $\bar a\bar z\bar a(\bar z\bar a\bar z)^{-1} = 1$, proving~(3).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:trefoil-main}(3)]
Let $\rho\colon F(a,b,z)\to R^\times$ be the unit-group homomorphism induced by the map $\pi$ of Lemma~\ref{lem:ordered-triangle}, where $R=D[T^{\pm 1}]$ has trivial automorphism $\sigma=\mathrm{id}_D$. First evaluate the left Fox Jacobian $J(W)$ of $W = (B^{-1} z a^2 z,\allowbreak\ a z a z^{-1} a^{-1} z^{-1})$ over~$R$. Since $r_2(z)$ contains no~$b$, $\partial_b^L r_2(z) = 0$ and
\[
  \partial_z^L r_2(z)
  = \bar a + \bar a\bar z\bar a(-\bar z^{-1}) + \bar a\bar z\bar a\bar z^{-1}\bar a^{-1}(-\bar z^{-1})
  = \bar a - \bar z\bar a - 1 \in D,
\]
using $\bar a\bar z\bar a\bar z^{-1} = \bar z\bar a$ and $\bar a\bar z\bar a\bar z^{-1}\bar a^{-1}\bar z^{-1} = 1$; applying the augmentation $\varepsilon_D\colon D\to\Z$ gives $\varepsilon_D(\partial_z^L r_2(z)) = 1 - 1 - 1 = -1\neq 0$, so $\partial_z^L r_2(z)\neq 0$. For $B_+^{-1} = a^{-4} b a^{-1} b^{-1}$ and $B_-^{-1} = a^{-4} b^{-1} a^{-1} b$ we obtain respectively
\begin{align*}
  \partial_b^L r_1^+(z) &= \bar a^{-4} + \bar a^{-4} T\bar a^{-1}(-T^{-1}) = -\bar a^{-5}(1-\bar a),\\
  \partial_b^L r_1^-(z) &= \bar a^{-4}(-T^{-1}) + \bar a^{-4} T^{-1}\bar a^{-1} = \bar a^{-5} T^{-1}(1-\bar a);
\end{align*}
in both cases $\partial_b^L r_1(z)\neq 0$ because $\bar a\neq 1$ in~$Q'$. Thus the submatrix of $J(W)$ in columns $(b,z)$ is upper triangular with nonzero diagonal entries in the domain~$R$, so the two rows of $J(W)$ are left $R$-linearly independent: $A\,J(W) = A'\,J(W)\Rightarrow A = A'$ for all $A,A'\in M_2(R)$.

For $(p,q)=(3,1)$ the inverse of $q$ modulo $6$ is $d=1$. Thus $U$ and $g$ are empty and $h=w=za$. Differentiating~\eqref{eq:trefoil-four-factor} at the killed rows gives $\partial^L c=\bar a^5(1-\bar a)\partial^L r_1+(1-\overline{za})\partial^L r_2$. In particular the $z$-component vanishes since $c\in F(a,b)$. Also $\partial^L(ztct^{-1})=\partial^L z+\bar z\pi(t)\partial^L c$. Substituting in the two rows as in~\eqref{eq:left-fox-chain} gives
\[
  J(W_t) = M_{\pi(t)}\,J(W), \qquad
  M_{\pi(t)} = I_2 + v\,\pi(t)\,\mu,
\]
where $v = \binom{\partial_z^L r_1(z)}{\partial_z^L r_2(z)}\bar z \in D^{2\times 1}\setminus\{0\}$, $\mu = \bigl(\bar a^5(1-\bar a),\,1-\overline{z a}\bigr)\in D^{1\times 2}\setminus\{0\}$, and $\mu v = 0$. Write $\pi(t) = g_t T^k$ with $g_t\in Q'$ and $k=\expb(t)$. Notice that $M_{g_t T^k}^{-1} = I_2 - v g_t T^k \mu$, because $\mu v=0$ and $T$ is central in $R=D[T^{\pm 1}]$.

Include the base $W$ by assigning it parameter $0$, hence matrix $I_2$. The indexed member $W_1$ instead has parameter $1$. If the pairs with parameters $\lambda,\lambda'\in\{0\}\cup\pi(F)$ were ordinarily equivalent, Lemma~\ref{lem:fox-moves} and left independence of the base rows would force
\[
 E=M_{\lambda'}M_\lambda^{-1}
   =I_2+v(\lambda'-\lambda)\mu\in\GE_2^\times(R).
\]
For the comparisons asserted in Theorem~\ref{thm:trefoil-main}(3), $\lambda'-\lambda$ has a nonzero coefficient $c_m$ at a nonzero extreme degree $m$. Choose the highest degree if it is positive and the lowest otherwise. In the equal nonzero degree case $c_m=g_{t'}-g_t\ne 0$ by linear independence of the group basis. The coefficient of $E$ there is $v(c_m\mu)$, a nonzero outer product since $v_2,c_m,\mu_1$ are nonzero in $D$. Since $\mu v=0$, Corollary~\ref{cor:outer-completable}(2) would make the following right ideal principal.
\[
  J_R := \mu_1 D + \mu_2 D = \bar a^5(1-\bar a) D + (1-\bar z\bar a) D
\]
The first generator gives $(1-\bar a)D$ since $\bar a^5$ commutes with $1-\bar a$ and is a unit. Now
\[
 1-\bar z=\big((1-\bar z\bar a)-(1-\bar a)\big)\bar a^{-1}.
\]
Consequently $J_R$ contains $1-\bar a,1-\bar z$. These generate the full augmentation ideal $I_{Q'}$ on the right by $1-gh=(1-g)h+(1-h)$ and $1-g^{-1}=-(1-g)g^{-1}$. Both original generators belong to this ideal, so $J_R=I_{Q'}$.

We claim $I_{Q'} = I_{Q'}^2$ because $Q'=[Q',Q']$ is perfect. Indeed, for any $x,y\in Q'$, writing $u=[x,y]$ and expanding $(1 - x y x^{-1} y^{-1})$ via $1 - g h = (1-g)h + (1-h)$ gives
\[
  1 - [x,y] = (1-x)(y x^{-1} y^{-1} - x^{-1} y^{-1}) + (1-y)(x^{-1} y^{-1} - y^{-1}) \in I_{Q'}^2,
\]
since both factors in parentheses have augmentation~$0$ and therefore belong to $I_{Q'}$; induction via $1 - u_1 u_2 = (1-u_1)u_2 + (1-u_2)$ extends $1-g\in I_{Q'}^2$ to every product of commutators $g\in [Q',Q']=Q'$. Now if $I_{Q'} = m_0 D$ were principal ($m_0\in D$), then $m_0\in I_{Q'} = I_{Q'}^2 = (m_0 D)(I_{Q'}) = m_0 I_{Q'}$, so $m_0 = m_0 h$ for some $h\in I_{Q'}$. Hence $m_0(1-h)=0$ in the domain~$D$. Because $\varepsilon_D(1-h) = 1 - 0 = 1\neq 0$, we have $1-h\neq 0$, forcing $m_0=0$ and $I_{Q'}=0$, contradicting $\bar a\neq 1$. Thus $W_t\not\sim W_{t'}$, proving Theorem~\ref{thm:trefoil-main}(3).
\end{proof}

\subsection{A $25$-multiplication stabilized $49$-letter presentation and its two parents}\label{subsec:c49}

Specializing $z\mapsto b$ collapses the ambient rank from three to two while identifying two distinct rank-three parents whose Fox exchange matrices behave oppositely prior to specialization.

\begin{proposition}[Stabilized $25$-product certificate and pre-specialization dichotomy]\label{prop:c49}
Let $B_- = b^{-1} a b a^4\in F(a,b)$, $c=[a,B_-]$, and $D_b = b(b c b^{-1}) = \texttt{bbaBabABA}\in F(a,b)$.
\begin{enumerate}
\item In $F(a,b,y)^3$ with fresh generator $y$, at most $25$ row multiplications take $(a,b,y)$ to $(W_{B_-}(D_b),y)$. The same bound from $(a,b,y)$ holds for $(C_{49},y)$ where $C_{49}=(c_{49,1},c_{49,2})$ is the following pair.
\begin{align*}
  c_{49,1} &= \texttt{aabAbaBabAbaBABabABaBAAB},\\
  c_{49,2} &= \texttt{aaabAbaBAbaabAbaBABBBBBAB},
\end{align*}
\item The two pairs $W_{B_-}(z\,z c z^{-1})$ and $W_{B_-}(z\,b c b^{-1})$ in $F(a,b,z)$ are ordinarily inequivalent. Their respective exchange matrices over $\Z[Q_{B_-}]$ satisfy $M_{\bar z}\in E_2$ and $M_{\bar b}\notin\GE_2^\times$. Under $z\mapsto b$ both pairs become $W_{B_-}(D_b)$ and the resulting quotient is trivial.
\end{enumerate}
\end{proposition}

\begin{proof}
Reverse the seven products for $W_{B_-}(b)$ in Section~\ref{subsec:trefoil-constructive}, leaving $y$ fixed. A product reverses at cost one by inverting its donor before and after. Apply Lemma~\ref{lem:general-exchange} with $x=t=b$, $s=y$, $A=4$, $L=5$. This gives $7+18=25$ products. For the second endpoint transport the entire sequence by simultaneously interchanging $a,b$ in every word and interchanging the first two indices of every tuple and move. These operations on the description of a path preserve its cost and together fix the starting tuple $(a,b,y)$. Invert the new first endpoint row and rotate the new second endpoint row left by its six-letter prefix \texttt{BBBBAB}, a conjugation by the inverse prefix. The resulting strings above have lengths $24$ and $25$. No swap is appended at the endpoint.

The parameters $z,b$ have different $b$-exponents, so Theorem~\ref{thm:trefoil-main}(3) applies. Theorem~\ref{thm:twobridge-main}(2) gives the inclusion for $\bar z$. For $\bar b$, the preceding extreme-coefficient proof with parameters $0,T$ excludes membership even after mapping to $D[T^{\pm1}]$. The substitutions into $D_b$ agree literally. The stabilized path proves triviality of the specialized quotient because killing $y$ recovers that quotient. It gives no ordinary two-row reduction of $C_{49}$.
\end{proof}

\begin{remark}[Ordered $14$-product inverse trefoil path at $B=b,t=1$]\label{rem:inv-trefoil-14}
At coefficient $B=b$ there is a two-row path from $W_b(z[a,b]^{-1})$ to $W_b(z)$ in $F(a,b,z)^2$ with $14$ products. Here is the schedule. Each line gives the receiving index, its signed conjugate and a signed conjugate of the donor. Multiply the two words in the order printed. Uppercase letters denote inverses.
\begin{small}
\begin{verbatim}
2 aabABZbABZazbaBA                      abABZAbABZb
1 BzbaBzbaBzbaBzbaBABzbaBabABZbABZbABZb BzbaBzbaBzbaBAA
1 baBzbaBABzbaBzbaBzbaBzbaBAAB          baabABZbABZbABZ
2 BzbaaaabABZbABZbABZbAABZb             BzbaaBzbaBA
2 BzbaBZABzbaaaabABZbAABZb              BzbaaBzbaBA
1 AABZbazABzbaaBzbaBZABzbaa             AABZbazbABZbA
2 azABABzbaaaBzbaBZbaZA                 azABzbABZb
1 ZAAAAABZbazABzbaaaaz                  ZAAAABZbaba
1 zABzbaZAAAAABZbabaZ                   zABABzbaaaa
2 ABZazaaazABABzbaZAzba                 ABZazABZbaba
1 azaazABzbaZAAAZA                      azaaazABZ
2 ZAZazaaazABaz                         ZAbaZAA
1 azBazaazAZA                           azaZAZ
1 zaazBazaZAZ                           zazAZA
\end{verbatim}
\end{small}
To check the representatives, cyclically reduce each word and compare up to rotation and inversion in its own slot. After line 14 the first product reduces to \texttt{zaazB}, conjugate to \texttt{Bzaaz}, and the donor is the inverse of \texttt{azaZAZ}. This cost counts word moves. Proposition~\ref{prop:trefoil-explicit-e2} counts transvections for the different parameter $t=z$.
\end{remark}

\section{Signed-exponent Baumslag--Solitar separation under ambient automorphisms}\label{sec:bs}

We now prove Theorem~\ref{thm:bs-main}. Unlike Theorem~\ref{thm:trefoil-main}(5), where $z$ appears outside the coefficient word $B\in F(a,b)$ and permits an ambient automorphism of $F(a,b,z)$ fixing $a,b$ to absorb $z$-free exchanges, the rank-two pair $V_t\in F(a,b)^2$ ties both generators together through the single defining relator $r = a^3 b a^{-2} b^{-1}$ of $G=\BS(2,3)$.

\subsection{Constructive $15$- and $28$-multiplication bounds and exponent-zero paths}\label{subsec:bs-constructive}

Recall from~\eqref{eq:bs-words}--\eqref{eq:vt-def} that in $F=F(a,b)$ we set $\tau = b a^{-1} b^{-1}$, $r = a^3\tau^2 = a^3 b a^{-2} b^{-1}$, $k = [\tau,a^3]$, and $h_t = t k t^{-1}$. Introduce a formal letter~$Z$, put $Y = \tau a \tau^{-1} = b a^{-1} b^{-1} a b a b^{-1}\in F(a,b)$, and define the marked template $U(Z) = \bigl(u_1(Z),u_2(Z)\bigr)\in (F(a,b)*\langle Z\rangle)^2$ by
\[
  u_1(Z) = a^3 Z^2, \qquad u_2(Z) = Y^{-1} Z a Z^{-1}.
\]
Specializing $Z\mapsto\tau$ gives $u_1(\tau) = a^3\tau^2 = r$ and $u_2(\tau) = (\tau a^{-1}\tau^{-1})\tau a\tau^{-1} = 1$, so $U(\tau) = (r,1)$. Specializing $Z\mapsto \tau h_t$ gives $u_1(\tau h_t) = a^3(\tau h_t)^2$ and
\[
  u_2(\tau h_t) = (\tau a^{-1}\tau^{-1})(\tau h_t) a (h_t^{-1}\tau^{-1}) = \tau(a^{-1} h_t a h_t^{-1})\tau^{-1} = \tau[a^{-1},h_t]\tau^{-1},
\]
so $U(\tau h_t) = V_t$. Put $P(Z) = Z a Z^{-1}$, so $u_2(Z)^{-1} = P(Z)^{-1} Y$ and conjugating $u_2(Z)^{-1}$ by $P(Z)^i$ gives $\bigl(u_2(Z)^{-1}\bigr)^{P(Z)^i} = P(Z)^{i-1} Y P(Z)^{-i}$. Multiplying these conjugates in increasing order $i=1,2,3$ telescopes to $Y^3 P(Z)^{-3} = \tau a^3 \tau^{-1} Z a^{-3} Z^{-1}$, and right-multiplying by $u_1(Z)^Z\,u_1(Z)^{-1} = (Z a^3 Z)(Z^{-2} a^{-3}) = Z a^3 Z^{-1} a^{-3}$ cancels $Z a^{-3} Z^{-1}$ to yield the five-factor identity in $F(a,b)*\langle Z\rangle$:
\begin{equation}\label{eq:bs-five-factor}
  k = [\tau,a^3]
  = \bigl(u_2(Z)^{-1}\bigr)^{P(Z)}\,\bigl(u_2(Z)^{-1}\bigr)^{P(Z)^2}\,\bigl(u_2(Z)^{-1}\bigr)^{P(Z)^3}\,u_1(Z)^Z\,u_1(Z)^{-1}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:bs-main}(1), (3), and~(4)]
The template has $L=4$ marked occurrences, and~\eqref{eq:bs-five-factor} gives $A=5$. Initially $u_2(\tau)=1$ and the two factors $r^\tau r^{-1}=k$ suffice. Lemma~\ref{lem:general-exchange} gives the bound $2+4+5+4=15$ and $\ncl{V_t}_F=\ncl{r}_F$. The relation $a^3 b a^{-2} b^{-1}=1$ gives precisely the indicated presentation of $\BS(2,3)$. Its abelianization is $\Z^2/\langle(1,0)\rangle\cong\Z$, generated by the image of $b$.

For the pairwise bound $(V_t,s)\sim (V_{t'},s)$ in~(3), write $z_1 = \tau h_t$ and $z_2 = \tau h_{t'} = z_1\Delta$ where $\Delta = h_t^{-1} h_{t'} = (t k^{-1} t^{-1})(t' k (t')^{-1})\in F(a,b)$. Because~\eqref{eq:bs-five-factor} holds identically in $Z$, $\Delta$ is a product of $A_\Delta = 5 + 5 = 10$ conjugates of signed rows of $U(Z)$ with $\Delta$ independent of~$Z$. Lemma~\ref{lem:general-exchange} applied to $U(Z)$ at $x=z_1$ with $A=A_\Delta=10$ and $L=4$ yields $(V_t,s) = (U(z_1),s)\sim (U(z_1\Delta),s) = (V_{t'},s)$ in at most $2(10) + 2(4) = 28$ row multiplications (improving $15+15=30$).

For~(4), take $s=b\in F(a,b)$. Starting from $(r,1,b) = (a^3 b a^{-2} b^{-1}, 1, b)$, inserting $b^{-1}$ from slot~$3$ after $a^3$ turns row~$1$ into $a^3(b^{-1})b a^{-2} b^{-1} = a b^{-1}$ ($1$~product); right-multiplying row~$1$ by $b$ from slot~$3$ gives $(a,1,b)$ ($2$~products); right-multiplying row~$2$ by row~$3$ gives $(a,b,b)$ ($3$~products); and right-multiplying row~$3$ by row~$2^{-1}$ gives $(a,b,1)$ in $4$ row multiplications. Composing $(V_t,b)\sim (r,1,b)$ ($15$~products) with $(r,1,b)\sim (a,b,1)$ ($4$~products) reduces $(V_t,b)$ to $(a,b,1)$ in at most $19$ multiplications.
\end{proof}

Before proving the signed-exponent obstruction, we verify that nonzero exponent is genuinely required: exponent-zero members can collapse to $(r,1)$ without any third row.

\begin{proposition}[Ordered exponent-zero reductions in $F(a,b)^2$]\label{prop:bs-zero-controls}
In $F(a,b)^2$, one has $V_a\sim (r,1)$ using at most $8$ row multiplications and $V_1\sim (r,1)$ using at most $6$ row multiplications.
\end{proposition}

\begin{proof}
Write $\texttt{A}=a^{-1}$ and $\texttt{B}=b^{-1}$, and execute the following $8$-step schedule from $V_a$ (at each step, freely conjugate or invert the receiving row and the other row to the printed representatives $u,v$ and replace the receiving row by $u v$):
{\small
\begin{align*}
  (1)\ &\text{row }1 \leftarrow \texttt{AAAbaBAbaBaaaabABAAAbaBAbaBabAB}\cdot\texttt{baBAbABAAAbaBabABaaa},\\
  (2)\ &\text{row }1 \leftarrow \texttt{AAAAbAABaaaabABaaabaB}\cdot\texttt{bABAAAbaBAbABaaabaBa},\\
  (3)\ &\text{row }2 \leftarrow \texttt{AAAbaBAbABaaabaBabAB}\cdot\texttt{baBAAAbAABaaabABaaa},\\
  (4)\ &\text{row }1 \leftarrow \texttt{AAAbAABaaabABaaabaB}\cdot\texttt{bABAAAbaBAAbaaBaa},\\
  (5)\ &\text{row }2 \leftarrow \texttt{AABaabABaaabaBAAb}\cdot\texttt{BabAABAbaa},\\
  (6)\ &\text{row }2 \leftarrow \texttt{AABabABaaabaBAb}\cdot\texttt{BabAABAbaa},\\
  (7)\ &\text{row }1 \leftarrow \texttt{AABAbaaBab}\cdot\texttt{BAAAbaa},\\
  (8)\ &\text{row }2 \leftarrow \texttt{AAAbaaB}\cdot\texttt{bAABaaa}.
\end{align*}}
Steps~(1)--(2) reduce $V_a$ to a conjugate-inverse pair of $V_1$, and steps~(3)--(8) carry $V_1$ (and hence $V_a$) to $(\texttt{bAABaaa}, 1)$, whose first entry conjugates by $a^3$ to $\texttt{aaabAAB} = r$. Thus $V_1\sim (r,1)$ in $6$ multiplications and $V_a\sim (r,1)$ in $8$ multiplications.
\end{proof}

\subsection{Skew Laurent structure of $\Z[\BS(2,3)]$ and signed-exponent invariance}\label{subsec:bs-obstruction}

Write $G=\BS(2,3)=\langle a,b\mid b a^2b^{-1}=a^3\rangle$ and $K=\ker(\expb:G\to\Z)=[G,G]$. This is an HNN extension of the infinite cyclic group $\langle a\rangle$ with associated subgroups $\langle a^2\rangle,\langle a^3\rangle$ identified by $a^2\mapsto a^3$. In a reduced expression $a^{e_0}b^{\epsilon_1}a^{e_1}\cdots b^{\epsilon_\ell}a^{e_\ell}$ there is no subword $b a^{2j} b^{-1}$ or $b^{-1}a^{3j}b$. The normal form theorem and Britton's lemma~\cite[Ch.~IV, \S2]{LS1977} imply that a reduced expression with $\ell>0$ represents a nonidentity element. Unique normal forms take $e_{i-1}$ in $\{0,1,2\}$ before $b$ and $\{0,1\}$ before $b^{-1}$, with $e_i\ne0$ between inverse stable letters and $e_\ell$ unrestricted. Every element of $G$ has a unique decomposition $q b^n$, $q\in K$, $n=\expb(qb^n)$. Hence for $D=\Z[K]$ and $\sigma(g)=bgb^{-1}$ on $K$ we have $R=\Z[G]=D[b^{\pm1};\sigma]$ with coefficients on the left. In particular $\tau=ba^{-1}b^{-1}$ and $Y=\tau a\tau^{-1}$ lie in $K$.

\begin{lemma}[Algebraic properties of $\BS(2,3)$ and the left ideal $L$]\label{lem:bs-structure}
In $G=\BS(2,3)$ with $K=\ker\expb$, $D=\Z[K]$, and $R=\Z[G]=D[b^{\pm 1};\sigma]$:
\begin{enumerate}
\item $G$ is torsion-free and locally indicable; consequently $D$ and $R$ are unital domains with $D^\times = \pm K$ and $R^\times = \pm G$.
\item The subgroup $J_0 = \langle a,\tau\rangle\le K$ has defining presentation $\langle a,\tau\mid a^3\tau^2 = 1\rangle$, and its subgroup $C = \langle a^3, a\tau\rangle\le J_0$ is free abelian of rank~$2$.
\item Set $d = \binom{d_1}{d_2} := \binom{1+\tau^{-1}}{\tau(a^{-1}-1)}\in D^{2\times 1}$. The left ideal $L = D d_1 + D d_2 = D(1+\tau) + D(a-1)$ of~$D$ is not principal; hence for every $\phi\in\Aut(G)$ and every $i\in\Z$, no completable row $q\in D^{1\times 2}$ satisfies $q\,\sigma^i(\phi(d)) = 0$.
\item Every group automorphism $\phi\in\Aut(G)$ satisfies $\expb\circ\phi = \expb$ on~$G$ (i.e.\ $\phi(K)=K$ and $\phi(b)\in K b$).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) A representative of minimal stable-letter length among the conjugates of an element is cyclically reduced. Indeed a pinch across the cyclic boundary could be rotated to an internal pinch and removed. If this length is positive, every positive power is reduced with positive stable-letter length. If the length is zero the representative belongs to the infinite cyclic base group. This proves torsion-freeness. By Brodski{\u{\i}}'s theorem~\cite{Brodskii1984}, in the form of Howie~\cite[Corollary~3.2]{Howie2000}, $G$ and its subgroups are locally indicable.

Here is a direct group-ring argument. For finite nonempty supports $A,B$ in a locally indicable group, the product set $AB$ has at least two elements with unique factorizations from $A\times B$ unless both sets are singletons. Induct on $|A|+|B|$. Translate the first set on the left and the second on the right to put $1$ in both, preserving multiplicities. Outside the singleton case, $\langle A,B\rangle$ maps onto $\Z$. At least one set then has two distinct heights. A highest product uses only highest slices of both sets, whose cardinalities sum to a strictly smaller number. Induction (or the singleton case) gives a uniquely represented product there. The lowest slices give another at a different height. Their coefficients in a product of two nonzero group-ring elements cannot cancel. This proves the domain assertion and forces the supports of inverse elements to be singletons with coefficients $\pm1$.

(2) Clearly $a^3\tau^2 = a^3 b a^{-2} b^{-1} = 1$ in~$G$. Let $\Gamma = \langle \tilde a,\tilde\tau \mid \tilde a^3\tilde\tau^2 = 1\rangle$, which is the amalgamated free product $\langle\tilde a\rangle *_{\tilde a^3 = \tilde\tau^{-2}} \langle\tilde\tau\rangle$ with infinite cyclic center $\langle z_0\rangle$, $z_0 = \tilde a^3 = \tilde\tau^{-2}$, and quotient $\Gamma/\langle z_0\rangle = (\Z/3\Z)*(\Z/2\Z)$. Every element of $\Gamma$ has a unique normal form $z_0^m s_1\cdots s_\ell$ where the syllables $s_j$ alternate between $\{\tilde a, \tilde a^2\}$ and $\{\tilde\tau\}$. Under the natural homomorphism $\Gamma\to J_0\le G$, $z_0\mapsto a^3$ ($a^3\neq 1$ in~$G$), so if $\ell=0$ then $z_0^m\mapsto a^{3m}=1\iff m=0$. If $\ell\ge 1$, conjugating any kernel candidate in $\Gamma$ to minimize $\ell$ reduces either to $\ell=1$---where $\tilde a^{3m+e}$ ($e\in\{1,2\}$) maps to $a^{3m+e}\neq 1$, and $z_0^m\tilde\tau$ maps to $a^{3m} b a^{-1} b^{-1}$, which has no $b a^{2r} b^{-1}$ pinch because $-1\notin 2\Z$---or to even length $\ell=2k\ge 2$ starting in $\{\tilde a,\tilde a^2\}$ and ending in $\tilde\tau$. In the latter case $z_0^m s_1 = \tilde a^{3m+e_1}$ with $3m+e_1\not\equiv 0\pmod 3$, every internal syllable $a^{e_j}$ ($e_j\in\{1,2\}$) satisfies $3\nmid e_j$ so no $b^{-1} a^{3r} b$ pinch occurs between consecutive copies of $\tau = b a^{-1} b^{-1}$, and each $\tau$ has internal exponent $-1\notin 2\Z$ so no $b a^{2r} b^{-1}$ pinch occurs either; hence its image in $G$ has Britton $b$-length $2k\ge 2$ and is nontrivial. Thus $\Gamma\xrightarrow{\sim} J_0$. In $\Gamma$, $z_0 = a^3 = \tau^{-2}$ is central, so $C = \langle a^3, a\tau\rangle$ is abelian; under $\Gamma\to (\Z/3\Z)*(\Z/2\Z)$, $a^3\mapsto 1$ while $a\tau$ maps to the free-product word $\bar a\bar\tau$ of infinite order, and $a^3$ has infinite order in $\langle a\rangle\le G$, so $C\cong\Z^2$.

(3) Since $\tau\in D^\times$ and $-a\in D^\times$, $d_1 = \tau^{-1}(1+\tau)$ and $d_2 = -\tau a^{-1}(a-1)$ generate the left ideal $L = D(1+\tau) + D(a-1)$. Reducing coefficients modulo~$2$ along the augmentation $\varepsilon_{\bmod 2}\colon D=\Z[K]\to\F_2$ sends both $1+\tau$ and $a-1$ to $0$, so $\varepsilon_{\bmod 2}(L)=\{0\}$ and $1\notin L$. Observe that $L$ contains the two commuting elements of $\Z[C]\subseteq D$:
\[
  p := a^3 - 1 = (a^2 + a + 1)(a - 1) \in L, \qquad
  q := a\tau + 1 = a(1+\tau) - (a - 1) \in L.
\]
Suppose for contradiction that $L = D\eta$ is principal ($\eta\in D$). Then $p = X\eta$ and $q = Y_0\eta$ for some $X,Y_0\in D$, with $\eta\neq 0$ since $p\neq 0$. Because $p$ and $q$ commute in $\Z[C]$, we have $(q X)\eta = q(X\eta) = q p = p q = p(Y_0\eta) = (p Y_0)\eta$, and right-cancelling $\eta\neq 0$ in the domain~$D$ yields $q X = p Y_0$. Choose a set $\mathcal{R}$ of right-coset representatives of $C$ in $K$ ($K = \bigsqcup_{r_0\in\mathcal{R}} C r_0$), so $D = \Z[K]$ is a free left $\Z[C]$-module with basis $\mathcal{R}$, and expand $X = \sum_{r_0\in\mathcal{R}} x_{r_0} r_0$ and $Y_0 = \sum_{r_0\in\mathcal{R}} y_{r_0} r_0$ ($x_{r_0},y_{r_0}\in\Z[C]$). Since $p,q\in\Z[C]$, equating left $\Z[C]$-coefficients of each $r_0\in\mathcal{R}$ in $q X = p Y_0$ gives $q x_{r_0} = p y_{r_0}$ in the commutative Laurent ring $\Z[C]\cong\Z[u^{\pm 1},v^{\pm 1}]$ ($u=a^3$, $v=a\tau$). Passing modulo $(p) = (u-1)$ to $\Z[v^{\pm 1}]$ sends $q\mapsto v+1\neq 0$, which is not a zero-divisor in $\Z[v^{\pm 1}]$, forcing $x_{r_0} = p z_{r_0}$ for some $z_{r_0}\in\Z[C]$. Summing over $r_0\in\mathcal{R}$ gives $X = p Z_0$ with $Z_0 = \sum_{r_0\in\mathcal{R}} z_{r_0} r_0\in D$. Then $p = X\eta = p(Z_0\eta)$, and left-cancelling $p = a^3 - 1\neq 0$ in~$D$ yields $1 = Z_0\eta\in D\eta = L$, contradicting $1\notin L$. Finally, by~(4) below, every $\phi\in\Aut(G)$ satisfies $\phi(K)=K$, so $\sigma^i\circ\phi|_K\in\Aut(K)$ extends to a ring automorphism $\psi\in\Aut(D)$ mapping $L$ onto $D\,\psi(d_1) + D\,\psi(d_2)$, which is therefore also nonprincipal; Corollary~\ref{cor:outer-completable}(1) implies that no completable row $q_0\in D^{1\times 2}$ satisfies $q_0\,\psi(d) = 0$.

(4) Use the affine homomorphism $a(x)=x+1$, $b(x)=3x/2$. The relation holds since conjugating translation by two by this dilation gives translation by three. Its restriction to $K$ consists of translations. In fact the homomorphism has nontrivial kernel, since $[a,\tau]$ is nontrivial by (2) and maps to the identity. For $\phi\in\Aut(G)$ the subgroup $K$ is characteristic and $\phi(b)\in Kb^\epsilon$, where $\epsilon=\pm1$. Write the image of $\phi(a)$ as translation by $s$. The normal closure of $a$ in $G$ is $K$, by killing $a$ in the presentation. Hence $\phi(a)$ normally generates $K$ in $G$. If $s=0$, the affine image of $K$ would be trivial, contrary to the image of $a$. The slope of $\phi(b)$ is $(3/2)^\epsilon$. Applying the representation to $\phi(b)\phi(a)^2\phi(b)^{-1}=\phi(a)^3$ now gives $2(3/2)^\epsilon s=3s$, so $\epsilon=1$. This is also a special case of modular invariance~\cite[\S2]{Levitt2007}, with the affine slope reciprocal to Levitt's modulus.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bs-main}(2) and~(5)]
Evaluate all left Fox derivatives in $R=\Z[G]=D[b^{\pm 1};\sigma]$ via the quotient map $F(a,b)\twoheadrightarrow G$. First compute $\partial^L r$ for $r = a^3 b a^{-2} b^{-1}$:
\[
  \partial_a^L r = 1 + a + a^2 - a^3 b(a^{-1} + a^{-2}) = 1 + a + a^2 - b(a + 1), \qquad
  \partial_b^L r = a^3 - 1 \neq 0.
\]
Next compute $J(V_t) = \partial^L V_t$ for $V_t = \bigl(a^3(\tau h_t)^2,\ \tau[a^{-1},h_t]\tau^{-1}\bigr)$ where $h_t = t k t^{-1}$ and $k = [\tau,a^3] = \tau r\tau^{-1} r^{-1}$. Since $\bar r = 1$ in~$G$, we have $\bar k = 1$, $\bar h_t = 1$, $\partial^L k = (\tau - 1)\partial^L r$, and $\partial^L h_t = \bar t(\tau - 1)\partial^L r$. Applying~\eqref{eq:left-fox-rule} to $v_{t,1} = a^3 \tau h_t \tau h_t$ and $v_{t,2} = \tau a^{-1} h_t a h_t^{-1}\tau^{-1}$ gives
\begin{align*}
  \partial^L v_{t,1}
  &= \partial^L(a^3\tau^2) + a^3\tau\,\partial^L h_t + a^3\tau^2\,\partial^L h_t
   = \bigl(1 + (1+\tau^{-1})\bar t(\tau - 1)\bigr)\partial^L r,\\
  \partial^L v_{t,2}
  &= \tau a^{-1}\partial^L h_t + \tau a^{-1} a(-\partial^L h_t)
   = \tau(a^{-1} - 1)\bar t(\tau - 1)\partial^L r,
\end{align*}
using $a^3\tau = \tau^{-1}$ and $\bar h_t = 1$ in~$G$. With $d = \binom{1+\tau^{-1}}{\tau(a^{-1}-1)}\in D^{2\times 1}$, $e_1 = \binom{1}{0}$, and
\begin{equation}\label{eq:bs-jacobian-factor}
  x_t := e_1 + d\,\bar t\,(\tau - 1) \in R^{2\times 1}, \qquad
  J(V_t) = x_t\,\partial^L r,
\end{equation}
every row of $J(V_t)$ is a left $R$-multiple of $\partial^L r$. Setting $m := (\tau - 1,\,-Y - Y^2 - Y^3)\in D^{1\times 2}$ ($Y=\tau a\tau^{-1}$), we have $(Y + Y^2 + Y^3)\tau(a^{-1}-1) = \tau(a + a^2 + a^3)(a^{-1}-1) = \tau(1 - a^3) = \tau(1 - \tau^{-2}) = \tau - \tau^{-1} = (\tau - 1)(1 + \tau^{-1})$, so $m d = 0$ in~$D$. Moreover, $m_1\partial^L r + m_2\partial^L(1) = (\tau - 1)\partial^L r$, so setting $M_t := I_2 + d\bar t m\in\GL_2(R)$ (with inverse $M_t^{-1} = I_2 - d\bar t m$ since $m d = 0$) gives $M_t e_1 = x_t$ and $J(V_t) = M_t\,J(r,1)$.

Now suppose $V_t\sim_{\mathrm{ord}+\Aut} V_{t'}$. Because $\alpha(u_i^{-1}) = \alpha(u_i)^{-1}$, $\alpha(g u_i g^{-1}) = \alpha(g)\alpha(u_i)\alpha(g)^{-1}$, and $\alpha(u_i u_j) = \alpha(u_i)\alpha(u_j)$ for every $\alpha\in\Aut(F(a,b))$, every automorphism step can be pushed past every preceding ordinary move to the beginning of the sequence, yielding a single $\alpha\in\Aut(F(a,b))$ and an \emph{ordinary} path $\alpha(V_t)\sim V_{t'}$ in $F(a,b)^2$. Since ordinary moves preserve normal closures, $\alpha(N) = \ncl{\alpha(V_t)}_F = \ncl{V_{t'}}_F = N$, so $\alpha$ descends to a group automorphism $\phi\in\Aut(G)$ (extended linearly to $\phi\in\Aut(R)$). In particular $\alpha(r)\in N$, so $\alpha(r) = \prod_{\nu=1}^s g_\nu r^{\epsilon_\nu} g_\nu^{-1}$ in $F(a,b)$, and evaluating left Fox derivatives over~$R$ gives
\[
  \partial^L\alpha(r) = c\,\partial^L r, \qquad c := \sum_{\nu=1}^s \epsilon_\nu\bar g_\nu \in R.
\]
Apply the left Fox chain rule~\eqref{eq:left-fox-chain} to $\alpha\colon F(a,b)\to F(a,b)$ with evaluation $\phi\circ(\text{quotient})$ on the source and $(\text{quotient})$ on the target: for any $u\in F(a,b)$, $\partial^L\alpha(u) = \phi(\partial^L u)\,J_\alpha$. Setting $u=r$ gives $c\,\partial^L r = \partial^L\alpha(r) = \phi(\partial^L r)\,J_\alpha$, and setting $u=V_t$ gives
\[
  J\bigl(\alpha(V_t)\bigr)
  = \phi\bigl(J(V_t)\bigr)\,J_\alpha
  = \phi(x_t)\,\phi(\partial^L r)\,J_\alpha
  = \phi(x_t)\,c\,\partial^L r.
\]
By Lemma~\ref{lem:fox-moves} applied to $\alpha(V_t)\sim V_{t'}$, there exists $E\in\GE_2^\times(R)$ such that $J(V_{t'}) = E\,J(\alpha(V_t))$, i.e.\ $x_{t'}\,\partial^L r = E\,\phi(x_t)\,c\,\partial^L r$. Because the second coordinate of $\partial^L r$ is $\partial_b^L r = a^3 - 1\neq 0$ and $R$ is a domain, right-cancelling $\partial_b^L r$ yields the fundamental column identity in $R^{2\times 1}$:
\[
  E\,\phi(x_t)\,c = x_{t'} \qquad \bigl(E\in\GE_2^\times(R),\ c\in R\setminus\{0\}\bigr),
\]
where $c\neq 0$ because $x_{t'}\neq 0$ (its degree-$0$ or degree-$\expb(t')$ term cannot vanish entirely: projecting via $\pi_{\mathrm{ab}}\colon R\to\Z[b^{\pm 1}]$, $a\mapsto 1$ sends $\tau\mapsto 1$ and $x_{t'}\mapsto e_1\neq 0$).

Apply the abelianization ring homomorphism $\pi_{\mathrm{ab}}\colon R\to\Z[b^{\pm 1}]$ ($\pi_{\mathrm{ab}}|_K = \varepsilon_K$). Since $\tau\in K$, $\pi_{\mathrm{ab}}(\tau - 1) = 0$, so $\pi_{\mathrm{ab}}(x_{t'}) = e_1$ and $\pi_{\mathrm{ab}}(\phi(x_t)) = e_1$ (as $\phi(\tau)\in K$ by Lemma~\ref{lem:bs-structure}(4)). Hence $\pi_{\mathrm{ab}}(E) e_1\,\pi_{\mathrm{ab}}(c) = e_1$ over $\Z[b^{\pm 1}]$, which reads $(\pi_{\mathrm{ab}}(E))_{11}\,\pi_{\mathrm{ab}}(c) = 1$. Therefore $\pi_{\mathrm{ab}}(c)\in\Z[b^{\pm 1}]^\times$ is a monomial $\pm b^{-r_0}$ and $(\pi_{\mathrm{ab}}(E))_{11} = \pm b^{r_0}$ for some $r_0\in\Z$. Because $\pi_{\mathrm{ab}}(\sum_k f_k b^k) = \sum_k \varepsilon_K(f_k) b^k$ cannot create degrees absent in $R$, the surviving $b^{r_0}$ in $(\pi_{\mathrm{ab}}(E))_{11}$ and $b^{-r_0}$ in $\pi_{\mathrm{ab}}(c)$ imply $\lo(E)\le r_0\le\hi(E)$ and $\lo(c)\le -r_0\le\hi(c)$, whence
\[
  \hi(E) + \hi(c) \ge 0, \qquad \lo(E) + \lo(c) \le 0.
\]

Now write $n = \expb(t)$ and $n' = \expb(t')$. Suppose first that $n > 0$. By Lemma~\ref{lem:bs-structure}(4), $\expb(\phi(\bar t)) = \expb(\bar t) = n$, so in $R = D[b^{\pm 1};\sigma]$ with left coefficients we have $\phi(\bar t) = q_\phi b^n$ for a unique element $q_\phi\in K\subseteq D^\times$ (incorporating the $K$-factors produced by $\phi(b)\in K b$). Since $\phi(\tau)\in K\setminus\{1\}$, $\phi(\tau) - 1\in D\setminus\{0\}$ and thus
\begin{align*}
  \phi(x_t)
  &= e_1 + \phi(d)\,q_\phi b^n\,\bigl(\phi(\tau) - 1\bigr)
   = e_1 + \phi(d)\,\theta\,b^n,\\
  \theta &:= q_\phi\,\sigma^n\bigl(\phi(\tau) - 1\bigr) \in D\setminus\{0\}.
\end{align*}
Because $n > 0$, $\hi(\phi(x_t)) = n$ with highest $b$-coefficient $\phi(d)\theta$. Put $i = \hi(E)$ (highest $b$-coefficient $E_i\in M_2(D)\setminus\{0\}$) and $j = \hi(c)$ (highest $b$-coefficient $c_j\in D\setminus\{0\}$). In the product $E\,\phi(x_t)\,c$, every monomial has $b$-degree at most $i + n + j$, and the unique contribution at $b^{i+n+j}$ is $(E_i b^i)(\phi(d)\theta b^n)(c_j b^j) = \kappa_+ b^{i+n+j}$, with left $D$-coefficient
\begin{equation}\label{eq:bs-extreme-term}
  \kappa_+ := E_i\,\sigma^i\bigl(\phi(d)\bigr)\,\sigma^i(\theta)\,\sigma^{i+n}(c_j) \in D^{2\times 1}.
\end{equation}
We claim $\kappa_+\neq 0$. By Lemma~\ref{lem:skew-laurent}, either $E_i\in\GL_2(D)$ (in which case $E_i\,\sigma^i(\phi(d))\neq 0$ because $\sigma^i(\phi(d))\neq 0$), or $E_i = p\eta q$ with $p\in D^{2\times 1}\setminus\{0\}$ completable, $q\in D^{1\times 2}$ completable, and $\eta\in D\setminus\{0\}$. In the second case, Lemma~\ref{lem:bs-structure}(3) ensures $q\,\sigma^i(\phi(d))\in D\setminus\{0\}$, and because $D$ is a domain with $p\neq 0$, $\eta\neq 0$, $\sigma^i(\theta)\neq 0$, and $\sigma^{i+n}(c_j)\neq 0$, their product $\kappa_+ = p\,\eta\,\bigl(q\,\sigma^i(\phi(d))\bigr)\,\sigma^i(\theta)\,\sigma^{i+n}(c_j)$ is nonzero. Therefore
\[
  \hi(x_{t'}) = \hi\bigl(E\,\phi(x_t)\,c\bigr) = i + n + j = n + \bigl(\hi(E) + \hi(c)\bigr) \ge n > 0.
\]
Write $\overline{t'}=q'b^{n'}$ with $q'\in K$. The column $x_{t'}=e_1+d q'\sigma^{n'}(\tau-1)b^{n'}$ has highest degree $\max(0,n')$ and lowest degree $\min(0,n')$, including $n'=0$ since it projects to $e_1$. Thus $n>0$ implies $n'\ge n>0$. For $n<0$ take $i=\lo(E)$ and $j=\lo(c)$. The expression in~\eqref{eq:bs-extreme-term} now gives the lowest coefficient, again nonzero by the same two alternatives for $E_i$. We obtain $\min(0,n')=i+n+j\le n<0$, hence $n'\le n<0$. Reversing the mixed path gives $n\ge n'$ in the positive case and $n\le n'$ in the negative case. If only one exponent is nonzero, starting there already gives a contradiction. This proves~\eqref{eq:signed-exp-inv}.

Suppose a mixed sequence makes either row of $V_t$ trivial, where $n\ne0$. Push all ambient automorphisms to the end. Since an automorphism takes only $1$ to $1$, the ordinary part already produces a blank. Lemma~\ref{lem:fox-moves} gives a matrix $E\in\GE_2^\times(R)$ such that $E M_t J(r,1)$ has a zero row. Multiply on the left by $S_0(1)$ if necessary to place the zero row last. Cancellation of $\partial_b^L r\ne0$ gives $(E M_t)_{21}=0$. An invertible upper triangular matrix over a domain has invertible diagonal entries. Indeed its bottom right entry has a right inverse and is therefore a unit, forcing the lower left entry of the inverse to vanish. The first diagonal entry then has a right inverse too. Factoring out the diagonal leaves a transvection. Hence $E M_t$, and therefore $M_t$, belongs to $\GE_2^\times(R)$.

Yet writing $\bar t=q_0 b^n$ gives $M_t=I_2+d q_0\sigma^n(m)b^n$. Its extreme coefficient at $n\ne0$ is a nonzero outer product. Corollary~\ref{cor:outer-completable}(2) would make $L$ principal, contradicting Lemma~\ref{lem:bs-structure}(3). This excludes any blank, including the endpoint $(r,1)$. Assertion~(5) follows by taking $t=b^n$ for every integer $n$.
\end{proof}

\begin{remark}[Replacing the blank by a generator]\label{rem:rank3-open}
In $F(a,b,v)$ one can still obtain a fixed-marking result. Put $Y_v=Yv^{-1}$, $k_v=Y_v^3a^{-3}$, $h=t k_v t^{-1}$, and
\[
 U_v(Z)=(a^3Z^2,Y_v^{-1}ZaZ^{-1}),\qquad t\in F(a,b,v).
\]
Then $U_v(\tau)=(r,v)$. The telescoping identity~\eqref{eq:bs-five-factor} with $Y_v$ in place of $Y$ has left side $k_v$. Lemma~\ref{lem:general-exchange} thus gives the same proper closure for $U_v(\tau h)$ and $(r,v)$, and a path with any spare in at most $2(5)+2(4)=18$ products. With spare $b$ the first two products of the base completion give $(a,v,b)$, which can be reordered to a basis.

Evaluate at $v=1$ over $\Z[G]$. Differentiating the five factors at $Z=\tau$ yields $\partial^L k_v=(\tau-1)\partial^L r-(Y+Y^2+Y^3)\partial^L v$, since $P(\tau)=Y$ and the base rows are killed. The changes from inserting $h$ have column $d$ as in~\eqref{eq:bs-jacobian-factor}. Hence
\[
 J(U_v(\tau h))=(I_2+d\bar t m)J(r,v).
\]
In particular the $v^{-1}$ in $k_v$ is essential to the second column. The rows of $J(r,v)$ are left independent by the $b,v$ columns. For distinct $b$-exponents an ordinary path would force $I_2+d(\overline{t'}-\bar t)m$ to be generalized elementary. At a nonzero extreme degree $i$ of the difference with coefficient $q_i$, the product $d q_i\sigma^i(m)$ gives the same contradiction to nonprincipality. If ambient automorphisms preserving $\ncl{r,v}$ are allowed, the two base derivatives can mix. The scalar argument for the blank no longer applies. This leaves the corresponding mixed equivalence problem unresolved.
\end{remark}

\section{Elementary exchange matrices on two-bridge and signed subgroups}\label{sec:matrices}

We now prove Theorem~\ref{thm:twobridge-main} and Corollary~\ref{cor:j0-companion}, establishing that on the knot-generator subgroup $H=\langle\bar a,\bar z\rangle\le Q_B$ (and on the trefoil subgroup $J_0\le\BS(2,3)$) the evaluated left Fox exchange matrices belong to the transvection subgroup $E_2$.

\subsection{Signed two-bridge prefix rotation and spare-row budget}\label{subsec:twobridge-word}

Fix odd integers $p>1$ and $q$ with $\gcd(p,q)=1$ and $0<|q|<p$, and recall from~\eqref{eq:twobridge-words} the signs $\epsilon_i = (-1)^{\lfloor i q/p\rfloor}$ ($i\in\Z$), alternating letters $x_i = a$ ($i$ even) and $x_i = z$ ($i$ odd), and reduced words in $F(a,z)$
\[
  w = \prod_{i=1}^{p-1} x_i^{\epsilon_i}, \qquad
  r = a w z^{-1} w^{-1}, \qquad
  \beta = w\widetilde{w},
\]
where $u\mapsto\widetilde{u}$ swaps $a\leftrightarrow z$. Because $p$ is odd, $i\mapsto p-i$ reverses parity ($x_{p-i} = \widetilde{x_i}$), and since $p\nmid i q$ for $1\le i\le p-1$ we have $\lfloor(p-i)q/p\rfloor = q - 1 - \lfloor i q/p\rfloor\equiv\lfloor i q/p\rfloor\pmod 2$ (as $q$ is odd), so $\epsilon_{p-i} = \epsilon_i$. Consequently $\widetilde{w} = \prod_{i=1}^{p-1} x_{p-i}^{\epsilon_i} = x_{p-1}^{\epsilon_{p-1}}\cdots x_1^{\epsilon_1}$ is the literal letter-reversal of~$w$, while $w^{-1} = x_{p-1}^{-\epsilon_{p-1}}\cdots x_1^{-\epsilon_1} = \prod_{j=p+1}^{2p-1} x_j^{\epsilon_j}$ because $\lfloor(2p-i)q/p\rfloor = 2q - 1 - \lfloor i q/p\rfloor\equiv 1 + \lfloor i q/p\rfloor\pmod 2$ ($\epsilon_{2p-i} = -\epsilon_i$) and $x_{2p-i} = x_i$. Since $\epsilon_0 = (-1)^0 = +1$ ($x_0^{\epsilon_0}=a$) and $\epsilon_p = (-1)^q = -1$ ($x_p^{\epsilon_p} = z^{-1}$), the $2p$-letter word~$r$ has the uniform product expression $r = \prod_{i=0}^{2p-1} x_i^{\epsilon_i}$ with indices read modulo~$2p$.

\begin{lemma}[Signed $(d-1)$-prefix rotation and commutator identity]\label{lem:twobridge-rotation}
Let $d\in\{1,\dots,2p-1\}$ satisfy $d q\equiv 1\pmod{2p}$, factor the literal $2p$-letter inverse word $r^{-1} = U V$ in $F(a,z)$ with prefix length $|U| = d-1$, and put $g = U^{-1}$ and $h = w g\in F(a,z)$. Then in the free group $F(a,z)$:
\begin{enumerate}
\item The literal rotation $VU$ equals $\widetilde r$ letter for letter. Thus $g r^{-1}g^{-1}=\widetilde r$ in the free group.
\item $[a,\beta] = [r,h]$ in $F(a,z)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $d q = 1 + 2p m$ ($m\in\Z$); note that $d$ is odd. For every $j\in\Z$, let $j q = p s + r_0$ with $s = \lfloor j q/p\rfloor$ and $0\le r_0\le p-1$. Then
\[
  (-d - j)q = -1 - 2p m - p s - r_0 = p(-2m - s - 1) + (p - 1 - r_0),
\]
and because $0\le p - 1 - r_0\le p - 1$, division by~$p$ gives the exact floor identity
\begin{equation}\label{eq:floor-odd-cong}
  \left\lfloor\frac{(-d - j)q}{p}\right\rfloor = -2m - 1 - \left\lfloor\frac{j q}{p}\right\rfloor
  \equiv 1 + \left\lfloor\frac{j q}{p}\right\rfloor \pmod 2 \qquad (\forall j\in\Z),
\end{equation}
so $\epsilon_{-d-j} = -\epsilon_j$ for every $j\in\Z$ (including $p\mid j$, whereas shifting by~$d$ instead of $d-1$ fails at $j=0$). Now write $r^{-1} = \bigl(\prod_{i=0}^{2p-1} x_i^{\epsilon_i}\bigr)^{-1} = \prod_{t=1}^{2p} x_{2p-t}^{-\epsilon_{2p-t}} = \prod_{t=1}^{2p} x_{-t}^{-\epsilon_{-t}}$. Factoring $r^{-1} = U V$ after the first $d-1$ letters ($1\le t\le d-1$ in~$U$, $d\le t\le 2p$ in~$V$) makes the $(j+1)$-st letter of the cyclic rotation $V U$ ($0\le j\le 2p-1$) correspond to $t\equiv d+j\pmod{2p}$, namely
\[
  x_{-(d+j)}^{-\epsilon_{-(d+j)}} = \widetilde{x_j}^{\,(-\epsilon_{-d-j})} = \widetilde{x_j}^{\,\epsilon_j},
\]
since $d$ is odd ($x_{-d-j} = x_{1+j} = \widetilde{x_j}$) and $-\epsilon_{-d-j} = \epsilon_j$ by~\eqref{eq:floor-odd-cong}. Thus $V U = \prod_{j=0}^{2p-1} \widetilde{x_j}^{\,\epsilon_j} = \widetilde{r}$, and because $U = g^{-1}$, we have $V U = U^{-1}(U V)U = g r^{-1} g^{-1}$, proving~(1).

For~(2), evaluate $r h r^{-1} h^{-1}$ with $h = w g$ and $g r^{-1} g^{-1} = \widetilde{r} = z\widetilde{w} a^{-1} \widetilde{w}^{-1}$:
\begin{equation}\label{eq:twobridge-comm}
\begin{aligned}
  [r,h]
  &= r w (g r^{-1} g^{-1}) w^{-1}
   = (a w z^{-1} w^{-1})\,w\,(z\widetilde{w} a^{-1} \widetilde{w}^{-1})\,w^{-1}\\
  &= a w\widetilde{w}\,a^{-1}\,(w\widetilde{w})^{-1}
   = [a,\beta],
\end{aligned}
\end{equation}
as claimed.
\end{proof}

For positive $q$ this is the rotation of March\'e~\cite[\S2, Lemma~1]{Marche2024}, with the convention change described in Section~\ref{subsec:context}. The peripheral commutator is also expressed there in Lemma~2 and in March\'e--Yoon~\cite[eq.~(25)]{MY2025}. We use the exact free-word form~\eqref{eq:twobridge-comm}.

\begin{corollary}[All-slope two-bridge spare-row exchange bound]\label{cor:twobridge-spare}
Under the hypotheses of Theorem~\ref{thm:twobridge-main}, for every $t\in F(a,b,z)$, every $\epsilon\in\{\pm 1\}$, and every third row~$s_0$, one has $\ncl{W}_{F(a,b,z)} = \ncl{W_t^\epsilon}_{F(a,b,z)}$ and $(W,s_0)\sim (W_t^\epsilon,s_0)$ using at most $4p + 6$ row multiplications.
\end{corollary}

\begin{proof}
Treat $z$ as the formal letter $Z$ and write $s=B^{-1}\beta$. By Lemma~\ref{lem:twobridge-rotation}(2),
\[
 [a,B]=r(r^{-1})^h(s^{-1})^{\beta a}s^\beta.
\]
Indeed the first two factors give $[a,\beta]$ and the last two give $\beta a\beta^{-1}B a^{-1}B^{-1}$. For $(p,q)=(3,1)$ we have $d=1$, $U=g=1$ and $h=Za$, recovering~\eqref{eq:trefoil-four-factor}. Inverting the four factors in reverse order covers the negative exchange. The words $w$ and $\widetilde w$ each have $(p-1)/2$ marked occurrences. Thus $\beta$ has $p-1$ and $r$ has $p$. Lemma~\ref{lem:general-exchange} applies with $A=4$ and $L=2p-1$, giving $4p+6$.
\end{proof}

\subsection{Transitive prefix reflections, finite-support right Fox lift, and proof of Theorem~\ref{thm:twobridge-main}}\label{subsec:twobridge-e2}

We now show that $\bar a$ and $\bar h$ generate the entire knot-generator subgroup $H=\langle\bar a,\bar z\rangle\le Q_B$, replacing topological relative-complex duality arguments by an elementary prefix-reflection calculation on the $2p$ prefixes of~$r$.

\begin{lemma}[Generation of $H$ by $\bar a$ and $\bar h$]\label{lem:prefix-reflections}
In $Q_B = F(a,b,z)/\ncl{B^{-1}\beta, r}$, let $H = \langle\bar a,\bar z\rangle$ and $H_0 = \langle\bar a,\bar h\rangle\le H$, where $h = w g$ is defined in Lemma~\ref{lem:twobridge-rotation}. Then $H_0 = H$.
\end{lemma}

\begin{proof}
For each integer $j\in\Z$, let $P_j\in H$ be the image in $Q_B$ of the product $\prod_{i=0}^{j-1} x_i^{\epsilon_i}$ (interpreting the product over negative ranges by group periodicity since $\bar r = \prod_{i=0}^{2p-1}\bar x_i^{\epsilon_i} = 1$ in $Q_B$, so $P_{j+2p} = P_j$ for all $j\in\Z$). Note that $P_0 = 1$, $P_1 = \bar a$, and $P_2 = \bar a\bar z^{\epsilon_1}$, so if $P_2\in H_0$ then $\bar z^{\epsilon_1} = \bar a^{-1} P_2\in H_0$ and hence $\bar z\in H_0$. It therefore suffices to prove that all $2p$ right cosets $H_0 P_j$ ($j\in\Z/2p\Z$) coincide with $H_0 = H_0 P_0$.

First take $1\le j\le p$. The part after the initial $a$ in the length-$j$ prefix has inverse equal to the length-$(j-1)$ suffix of $r$, because $\epsilon_{2p-k}=-\epsilon_k$ for $1\le k\le j-1<p$. In $Q_B$ that suffix evaluates to $P_{1-j}^{-1}$. Hence
\[
 P_j=\bar a P_{1-j}\qquad(1\le j\le p).
\]
The reflected indices $1-j$ in this range are exactly the complementary half of the residues. By symmetry of equality of cosets,
\[
 H_0P_j=H_0P_{1-j}\qquad(j\bmod 2p).
\]
The group-element identity before passing to cosets is only needed on the indicated half. In particular no sign reversal is used at index $p$.

Let $T_j$ denote the evaluated length-$j$ prefix of $\widetilde r$, extended periodically since $\overline{\widetilde r}=1$ by Lemma~\ref{lem:twobridge-rotation}. Similarly $T_j=\bar z T_{1-j}$ for $1\le j\le p$. Since $\bar w\bar z=\bar a\bar w$, multiplication by $\bar w$ on the left gives
\[
 H_0\bar w T_j=H_0\bar w T_{1-j}\qquad(j\bmod 2p)
\]
by the same symmetry. A length-$t$ prefix of $r^{-1}$ evaluates to $P_{-t}$ by inversion of the corresponding suffix of $r$. Reading the periodic word $r^{-1}$ from the cut after $U$ gives $\bar U T_j=P_{1-d-j}$, hence
\[
 \bar w T_j=\bar w\bar g P_{1-d-j}=\bar h P_{1-d-j}.
\]
As $\bar h\in H_0$, setting $k=1-d-j$ gives the second coset reflection
\[
 H_0P_k=H_0P_{1-2d-k}\qquad(k\bmod 2p).
\]
Composing the two involutions $k\mapsto 1 - k$ and $k\mapsto 1 - 2d - k$ on $\Z/2p\Z$ produces the translation $k\mapsto 1 - (1 - 2d - k) = k + 2d \pmod{2p}$. Since $\gcd(d,2p)=1$, we have $\gcd(2d,2p) = 2$, so repeated translations by $2d$ make $H_0 P_{2m} = H_0 P_0 = H_0$ for every even residue $2m\in\Z/2p\Z$ (and in particular $H_0 P_2 = H_0$, while $k\mapsto 1-k$ maps even residues onto all odd residues as well). Hence $H_0 P_j = H_0$ for all $j\in\Z/2p\Z$, so $\bar z\in H_0$ and $H_0 = H$.
\end{proof}

Next we set up the right Fox inner-Jacobian homomorphism on an arbitrary two-generator presentation of a subgroup. Let $E = F(e_1,e_2)$ be free on $(e_1,e_2)$ and let $\psi\colon E\to Q_B$ be a group homomorphism with image $H_0 = \langle\bar e_1,\bar e_2\rangle\le Q_B$ (writing $\bar f = \psi(f)$). The $\psi$-evaluated \emph{right} Fox derivatives $D_1,D_2\colon E\to\Z[Q_B]$ are uniquely defined by $D_i(e_j) = \delta_{i j}$ and
\begin{equation}\label{eq:right-fox-rule}
  D_i(u v) = D_i(u)\,\bar v + D_i(v), \qquad
  D_i(u^{-1}) = -D_i(u)\,\bar u^{-1} \qquad (u,v\in E),
\end{equation}
assembling into the column $D(f) = \binom{D_1(f)}{D_2(f)}\in\Z[H_0]^{2\times 1}$ satisfying the right fundamental identity
\[
  \delta\,D(f) = 1 - \bar f, \qquad \delta := (1 - \bar e_1,\,1 - \bar e_2) \in \Z[H_0]^{1\times 2}.
\]

\begin{lemma}[Right Fox inner Jacobians and finite-support relator lift]\label{lem:right-fox-lift}
With $E=F(e_1,e_2)$, $\psi\colon E\to Q_B$, $H_0=\psi(E)$, and $\delta=(1-\bar e_1,1-\bar e_2)$ as above:
\begin{enumerate}
\item For each $f\in E$, define $N_f := I_2 - D(f)\delta \in M_2(\Z[Q_B])$. Then $N_{f_1 f_2} = N_{f_1} N_{f_2}$ for all $f_1,f_2\in E$, $N_1 = I_2$, $N_f\in\GE_2^\times(\Z[H_0])\le\GE_2^\times(\Z[Q_B])$, and in the abelian quotient $\GE_2^\times(\Z[Q_B])/E_2(\Z[Q_B])$ (recall~\eqref{eq:diag-norm}--\eqref{eq:whitehead-swap}) one has
\begin{equation}\label{eq:nf-def}
  N_f \equiv \diag(\bar f,1) \pmod{E_2(\Z[Q_B])};
\end{equation}
in particular, $N_f\in E_2(\Z[Q_B])$ whenever $\bar f\in [H_0,H_0]$ (and a fortiori whenever $\bar f = 1$).
\item Suppose a column $w_0 = \binom{w_{0,1}}{w_{0,2}}\in\Z[H_0]^{2\times 1}$ satisfies $\delta w_0 = 0$. Then there exists a word $R\in\ker\psi\trianglelefteq E$ (so $\bar R = 1$) such that $D(R) = w_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Using~\eqref{eq:right-fox-rule} and $\delta D(f_2) = 1 - \bar f_2$, compute directly:
\begin{align*}
  \bigl(I_2 - D(f_1)\delta\bigr)\bigl(I_2 - D(f_2)\delta\bigr)
  &= I_2 - D(f_1)\delta - D(f_2)\delta + D(f_1)\bigl(\delta D(f_2)\bigr)\delta\\
  &= I_2 - \bigl(D(f_1)\bar f_2 + D(f_2)\bigr)\delta
   = N_{f_1 f_2},
\end{align*}
because $-D(f_1) + D(f_1)(1 - \bar f_2) = -D(f_1)\bar f_2$. Taking $f_2=f_1^{-1}$ gives $N_f^{-1} = N_{f^{-1}}$, and on the generators $e_1,e_2$ we have
\begin{align*}
  N_{e_1} &= \begin{pmatrix} \bar e_1 & \bar e_2 - 1 \\ 0 & 1 \end{pmatrix}
  = \diag(\bar e_1,1)\,E_{12}\bigl(\bar e_1^{-1}(\bar e_2 - 1)\bigr),\\
  N_{e_2} &= \begin{pmatrix} 1 & 0 \\ \bar e_1 - 1 & \bar e_2 \end{pmatrix}
  = \diag(1,\bar e_2)\,E_{21}\bigl(\bar e_2^{-1}(\bar e_1 - 1)\bigr),
\end{align*}
both lying in $\GE_2^\times(\Z[H_0])$. In the quotient by $E_2$, the two possible placements of a diagonal unit have equal classes by~\eqref{eq:whitehead-swap}. Those classes commute since representatives in opposite slots commute, and they generate the quotient. In particular $N_{e_1}\equiv\diag(\bar e_1,1)$ and
\[
  \diag(1,\bar e_2) = \diag(\bar e_2,1)\,\diag(\bar e_2^{-1},\bar e_2) \equiv \diag(\bar e_2,1) \pmod{E_2(\Z[Q_B])},
\]
so the homomorphisms $f\mapsto N_f\bmod E_2$ and $f\mapsto\diag(\bar f,1)\bmod E_2$ agree on generators and hence on all of $E$. The latter factors through the abelianization of $H_0$, proving~(1). The argument works over $\Z[H_0]$ itself as well as over any containing group ring.

(2) For $k\in H_0$ choose a preimage $\sigma(k)\in E$, with $\sigma(1)=1$. Only finitely many of these choices enter any one lift. Use the relators
\[
  X_{i,k} := \sigma(\bar e_i k)^{-1}\, e_i\, \sigma(k) \in \ker\psi \qquad (i\in\{1,2\},\ k\in H_0).
\]
Because $\bar X_{i,k} = 1$, $D(u v) = D(u)\bar v + D(v)$ is additive on products of elements of $\ker\psi$: $D(Y_1 Y_2) = D(Y_1) + D(Y_2)$ and $D(Y_1^{-1}) = -D(Y_1)$ for all $Y_1,Y_2\in\ker\psi$. Now compute $D(X_{i,k})$ via~\eqref{eq:right-fox-rule}. Write $u = \sigma(\bar e_i k)$, so $\bar u = \bar e_i k$ and $D(u^{-1}) = -D(u) k^{-1}\bar e_i^{-1}$:
\begin{align*}
  D\bigl(u^{-1} e_i\sigma(k)\bigr)
  &= D(u^{-1})\bar e_i k + D(e_i) k + D\bigl(\sigma(k)\bigr)\\
  &= -D\bigl(\sigma(\bar e_i k)\bigr) + f_i\,k + D\bigl(\sigma(k)\bigr),
\end{align*}
where $f_1 = \binom{1}{0}$ and $f_2 = \binom{0}{1}$. Now expand $w_{0,i} = \sum_{k\in H_0} c_{i,k}\,k\in\Z[H_0]$ ($c_{i,k}\in\Z$, finitely many nonzero) and form the finite product in $\ker\psi$ (in any fixed order)
\[
  R := \prod_{i=1}^2 \prod_{k\in H_0} X_{i,k}^{\,c_{i,k}} \in \ker\psi.
\]
By additivity of $D$ on $\ker\psi$,
\begin{align*}
  D(R)
  &= \sum_{i=1}^2 \sum_{k\in H_0} c_{i,k}\Bigl(f_i\,k + D\bigl(\sigma(k)\bigr) - D\bigl(\sigma(\bar e_i k)\bigr)\Bigr)\\
  &= w_0 + \sum_{i=1}^2 \sum_{k\in H_0} c_{i,k}\,D\bigl(\sigma(k)\bigr) - \sum_{i=1}^2 \sum_{m\in H_0} c_{i,\bar e_i^{-1} m}\,D\bigl(\sigma(m)\bigr).
\end{align*}
The hypothesis $\delta w_0 = 0$ says $(1-\bar e_1) w_{0,1} + (1-\bar e_2) w_{0,2} = 0$ in $\Z[H_0]$; reading the integer coefficient of each $m\in H_0$ gives $\sum_{i=1}^2 (c_{i,m} - c_{i,\bar e_i^{-1} m}) = 0$ for every $m\in H_0$. Since $\sigma(1)=1$ has $D(\sigma(1))=0$ and every coefficient of $D(\sigma(m))$ cancels identically across $i=1,2$, the two telescoping sums cancel to~$0$, leaving $D(R) = w_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:twobridge-main}]
(1) Let $c = [a,B]$, $h_t^\epsilon = t c^\epsilon t^{-1}$, and $z' = z h_t^\epsilon$. In $Q_B$, $\bar s = \bar B^{-1}\bar\beta = 1$ gives $\bar B = \bar\beta$, while Lemma~\ref{lem:twobridge-rotation}(2) gives $[\bar a,\bar B] = [\bar a,\bar\beta] = [\bar r,\bar h] = 1$ since $\bar r = 1$. Thus $\bar c = 1$, $\overline{h_t^\epsilon} = 1$, and $\overline{z'} = \bar z$. Differentiating $z' = z t c^\epsilon t^{-1}$ via~\eqref{eq:left-fox-rule} gives $\partial^L z' = \partial^L z + \bar z\,\epsilon\bar t\,\partial^L c$. Since $B = \beta s^{-1}$ and $[a,\beta] = [r,h]$ in $F(a,b,z)$, differentiating $c = [a,B]$ at $\bar B = \bar\beta$ and $\bar a\bar\beta = \bar\beta\bar a$ gives
\begin{align*}
  \partial^L c
  &= (1 - \bar\beta)\,\partial^L a + (\bar a - 1)\,\partial^L(\beta s^{-1})
   = \partial^L[a,\beta] + (\bar a - 1)(-\bar\beta)\,\partial^L s\\
  &= \partial^L[r,h] + \bar\beta(1 - \bar a)\,\partial^L s
   = \bar\beta(1 - \bar a)\,\partial^L s + (1 - \bar h)\,\partial^L r
   = \mu\,J(W),
\end{align*}
because $\bar\beta$ commutes with $\bar a$ and $\partial^L[r,h]=(1-\bar h)\partial^L r$ at $\bar r=1$. In the chain rule the Jacobian of the substitution differs from the identity only in its third \emph{row}, by $\bar z\,\epsilon\bar t\,\mu J(W)$. Multiplying on the left by $J(W)$ gives~\eqref{eq:twobridge-jac}. Also $\partial_z^L c=0$ since $B$ contains no $z$, and the formula for $\partial^L c$ gives $\partial_z^L c=\mu v\bar z^{-1}$. Hence $\mu v=0$.

(2) Take $E = F(e_1,e_2)$ with $\psi(e_1) = \bar a$ and $\psi(e_2) = \bar h$; by Lemma~\ref{lem:prefix-reflections}, $\psi(E) = H_0 = H = \langle\bar a,\bar z\rangle$. Define the constant change-of-basis matrix
\[
  P=\diag(\bar\beta,1)\in \GE_2^\times(\Z[H])\le\GE_2^\times(\Z[Q_B]),
\]
since $\beta\in F(a,z)\Rightarrow\bar\beta\in H$. Then $\mu = \bigl(\bar\beta(1-\bar a),\,1-\bar h\bigr) = (1-\bar a,\,1-\bar h)\,P = \delta\,P$. Put $w_0 := P v\in\Z[H]^{2\times 1}$ (note $v = \binom{\bar B^{-1}\partial_z^L\beta}{\partial_z^L r}\bar z = \binom{\bar\beta^{-1}\partial_z^L\beta}{\partial_z^L r}\bar z$ has entries in $\Z[H]$ because $\beta,r\in F(a,z)$). Moreover, $\delta w_0 = (\delta P)v = \mu v = 0$. Lemma~\ref{lem:right-fox-lift}(2) therefore produces $R\in\ker\psi$ ($\bar R = 1$) with $D(R) = P v$.

For any group element $k_0\in H$, pick $k\in E$ with $\psi(k) = k_0$. Since $\bar R = 1$, we have $\overline{k^{-1} R^{\mp 1} k} = 1$ and, by~\eqref{eq:right-fox-rule},
\[
  D\bigl(k^{-1} R^{\mp 1} k\bigr)
  = D(k^{-1})\bar k + \mp D(R)\bar k + D(k)
  = \mp D(R)\,k_0
  = \mp P v\,k_0.
\]
Hence
\begin{align*}
  I_2 \pm v\,k_0\,\mu
  &= P^{-1}\bigl(I_2 \pm P v\,k_0\,\delta\bigr) P\\
  &= P^{-1}\Bigl(I_2 - D\bigl(k^{-1} R^{\mp 1} k\bigr)\delta\Bigr) P
   = P^{-1}\,N_{k^{-1} R^{\mp 1} k}\,P.
\end{align*}
By Lemma~\ref{lem:right-fox-lift}(1), $N_{k^{-1} R^{\mp 1} k}\in E_2(\Z[Q_B])$, and because $P = \diag(\bar\beta,1)\in\GE_2^\times(\Z[Q_B])$ normalizes $E_2(\Z[Q_B])$ by~\eqref{eq:diag-norm}, it follows that $I_2\pm v k_0\mu\in E_2(\Z[Q_B])$ for every $k_0\in H$. Finally, for an arbitrary $\lambda = \sum_{\nu=1}^N \epsilon_\nu k_\nu\in\Z[H]$ ($\epsilon_\nu\in\{\pm 1\}$, $k_\nu\in H$), $\mu v = 0$ implies $(v\lambda_1\mu)(v\lambda_2\mu) = 0$, so
\[
  M_\lambda = I_2 + v\lambda\mu = \prod_{\nu=1}^N (I_2 + \epsilon_\nu v k_\nu \mu) \in E_2(\Z[Q_B]),
\]
proving~(2). In fact all these factors can be taken over $\Z[H]$. For $B=b$ elimination gives $\bar b=\bar\beta\in H$, hence $Q_b=H$. To see the limits of the general assertion, take the trefoil with $B=B_\pm$. The projection of Lemma~\ref{lem:ordered-triangle} maps $H$ onto the nonabelian group $Q'$ in degree zero and $\langle\bar a,\bar B\rangle$ onto a cyclic group since $\bar B$ maps to the fifth power of the image of $a$. Moreover $\bar b$ has degree one, and the proof of Theorem~\ref{thm:trefoil-main}(3) excludes $M_{\bar b}$ from $\GE_2^\times$ even after projection. Thus the peripheral image can be smaller than $H$, and unrestricted coefficients are impossible in general.
\end{proof}

\begin{proposition}[Left-unit rule and explicit trefoil transvection count in {$E_2(\Z[B_3])$}]\label{prop:trefoil-explicit-e2}
In the setting of Lemma~\ref{lem:right-fox-lift}(1) with $E=F(e_1,e_2)$ and $\psi(E)=H$, suppose $C\in\GE_2^\times(\Z[Q_B])$, $R_0\in\ker\psi$, and a unit $u\in H$ satisfy $\mu C = \delta$ and $C^{-1} v = D(R_0)\,u$. Then for every $k_0 = \psi(k)\in H$ and $\epsilon\in\{\pm 1\}$, choosing $k_u = u_E k\in E$ (where $\psi(u_E) = u$ sits on the \emph{left} of $k_0$) gives
\[
  I_2 + \epsilon v k_0 \mu = C\,N_{k_u^{-1} R_0^{-\epsilon} k_u}\,C^{-1} \in E_2(\Z[Q_B]);
\]
moreover, $I_2 + v\lambda\mu\in\GE_2^\times(\Z[Q_B])$ already holds whenever $u\lambda\in\Z[\langle\bar e_i\rangle]$ for $i=1$ or~$2$ (a sufficient condition, since Theorem~\ref{thm:twobridge-main}(2) holds on all of $\Z[H]$). For the trefoil $(p,q)=(3,1)$ directly on the standard generators $(e_1,e_2)=(a,z)$ of $H\le Q_B$ (identifying $H\cong B_3$ when $B=b$), taking
\begin{align*}
  C &= \diag(\bar\beta^{-1},1)\,E_{12}(-1)\,\diag(1,\bar a^{-1})
   = \begin{pmatrix} \bar\beta^{-1} & -\bar\beta^{-1}\bar a^{-1} \\ 0 & \bar a^{-1} \end{pmatrix} \in \GE_2^\times(\Z[H]),\\
  R_0 &= r = a z a z^{-1} a^{-1} z^{-1},
\end{align*}
yields $\mu C=(1-\bar a,1-\bar z)=\delta$ and $C^{-1}v=D(r)\,\overline{zazaz}$. At $k_0=\bar z$ and $\epsilon=1$, the displayed construction uses $14$ transvections plus diagonal units, or at most $11$ plus diagonal units after grouping runs. A factorization using transvections alone takes at most $13$ factors.
\end{proposition}

\begin{proof}
Because $D(k_u^{-1} R_0^{-\epsilon} k_u) = -\epsilon D(R_0)\,\psi(k_u) = -\epsilon D(R_0)\,u k_0 = -\epsilon(C^{-1} v)k_0$, we have
\[
  C\,N_{k_u^{-1} R_0^{-\epsilon} k_u}\,C^{-1}
  = C\bigl(I_2 + \epsilon C^{-1} v k_0 \delta\bigr)C^{-1}
  = I_2 + \epsilon v k_0 (\delta C^{-1})
  = I_2 + \epsilon v k_0 \mu,
\]
and if $u\lambda\in\Z[\langle\bar e_i\rangle]$, then $\lambda\in u^{-1}\Z[\langle\bar e_i\rangle]\subseteq\Z[H]$, so $I_2 + v\lambda\mu\in E_2(\Z[Q_B])\subseteq\GE_2^\times(\Z[Q_B])$ by Theorem~\ref{thm:twobridge-main}(2). For $(p,q)=(3,1)$, $\mu = \bigl(\bar\beta(1-\bar a), 1-\bar z\bar a\bigr)$, so
\begin{align*}
  \mu C &= \bigl(1-\bar a,\ -\bar a^{-1}(1-\bar a) + (1-\bar z\bar a)\bar a^{-1}\bigr)\\
  &= \bigl(1-\bar a,\ -\bar a^{-1} + 1 + \bar a^{-1} - \bar z\bigr)
   = (1-\bar a,\,1-\bar z).
\end{align*}
Meanwhile $v = \binom{1 + \bar\beta^{-1}\bar z}{\bar a\bar z - \bar a\bar z\bar a - \bar z}$ and $C^{-1} = \bigl(\begin{smallmatrix} \bar\beta & 1 \\ 0 & \bar a \end{smallmatrix}\bigr)$, so
\[
  C^{-1} v = \begin{pmatrix} \bar\beta + \bar z + \bar a\bar z - \bar a\bar z\bar a - \bar z \\ \bar a^2\bar z - \bar a^2\bar z\bar a - \bar a\bar z \end{pmatrix}
  = \begin{pmatrix} \bar z\bar a^2\bar z + \bar a\bar z - \bar a\bar z\bar a \\ \bar a^2\bar z - \bar a^2\bar z\bar a - \bar a\bar z \end{pmatrix},
\]
To check the suffixes, omit bars inside the group ring and put $\Delta=aza=zaz$. The right derivatives are
\[
 D_1(r)=a^{-1}+\Delta^{-1}-(za)^{-1},\qquad
 D_2(r)=a\Delta^{-1}-\Delta^{-1}-z^{-1}.
\]
Indeed the first suffix in $D_1(r)$ evaluates to $a^{-1}$ because $r=1$. For $u=zazaz=\Delta az$ we have
\[
 a^{-1}u=za^2z,\qquad \Delta^{-1}u=az,\qquad
 (za)^{-1}u=\Delta,\qquad z^{-1}u=azaz=a^2za.
\]
Substitution gives $D(r)u=C^{-1}v$. When $k_0=\bar z$ and $\epsilon=1$, free reduction of $(zazaz^2)^{-1}r^{-1}(zazaz^2)$ gives \texttt{ZZAAZAzazazz}. This word has twelve letters and nine runs,
\[
 z^{-2},\ a^{-2},\ z^{-1},\ a^{-1},\ z,\ a,\ z,\ a,\ z^2.
\]
Each generator power in $N$ costs a diagonal and one transvection by triangularity, with diagonal $\diag(a^j,1)$ for $a^j$ and $\diag(1,z^j)$ for $z^j$. The two triangular directions are upper for $a$ and lower for $z$. Moving the diagonals to the right by~\eqref{eq:diag-norm} preserves these directions. The separate exponent sums in the middle word are $-1$ for $a$ and $1$ for $z$. Thus its diagonal product is $D_*=\diag(a^{-1},z)$. Conjugation by $C$ adds two transvections, from $E_{12}(-1)$ and its inverse. This accounts for $12+2$ or $9+2$ transvections \emph{with diagonal units allowed}.

To remove the diagonal units, write $L(t)=E_{21}(t)$ and $U(t)=E_{12}(t)$. Direct multiplication gives
\[
 L(a-1)U(1)L(a^{-1}-1)U(-a)=\diag(a^{-1},a).
\]
Conjugate by $\diag(1,az)$ to obtain $D_*$ since $(az)a(az)^{-1}=z$. This gives four transvections in order $L,U,L,U$. Insert them just after the nine factors of the grouped middle word. The ninth factor is lower, so it combines with the first of the four. The last of the four combines with the upper transvection in $C^{-1}$ after commuting its intervening diagonal past it by conjugation. The diagonal parts of $C$ and $C^{-1}$ cancel in pairs on being moved to the right. This leaves at most $9+2+4-2=13$ transvections. All these prices concern matrix multiplication. None provides a path of free-group moves.
\end{proof}

\begin{corollary}[Exact specialized coefficient set over $D{[T^{\pm 1}]}$]\label{cor:exact-coeff-set}
Under the specialization $\pi\colon Q_{B_\pm}\twoheadrightarrow Q'\times\langle T\rangle$ of Lemma~\ref{lem:ordered-triangle} into $R = D[T^{\pm 1}]$ ($D=\Z[Q']$), one has
\begin{align*}
  &\bigl\{\lambda\in D[T^{\pm 1}] : I_2 + v\lambda\mu \in \GE_2^\times(D[T^{\pm 1}])\bigr\}\\
  &\qquad = \bigl\{\lambda\in D[T^{\pm 1}] : I_2 + v\lambda\mu \in E_2(D[T^{\pm 1}])\bigr\} = D,
\end{align*}
where $D = \Z[Q']$.
\end{corollary}

\begin{proof}
The positive factorization above takes place over $\Z[H]$ and $\pi(H)=Q'$, giving $I_2+v\lambda\mu\in E_2(D)$ for all $\lambda\in D$. Conversely, if $\lambda\notin D$, choose its highest degree $k$ when this is positive and its lowest degree otherwise. Then $k\ne0$ and $v_2\lambda_k\mu_1\ne0$ in $D$. The extreme coefficient $v(\lambda_k\mu)$ of $I_2+v\lambda\mu$ would, under generalized elementarity, force the augmentation ideal to be principal as in the proof of Theorem~\ref{thm:trefoil-main}(3). This contradiction proves the exact description in the specialized ring.
\end{proof}

\subsection{Proof of Corollary~\ref{cor:j0-companion}: signed transpose on $\Z[J_0]$}\label{subsec:j0-proof}

\begin{proof}[Proof of Corollary~\ref{cor:j0-companion}]
By Lemma~\ref{lem:bs-structure}(2), $J_0 = \langle a,\tau\rangle\le K\le G=\BS(2,3)$ has presentation $\langle a,\tau \mid a^3\tau^2 = 1\rangle$. Because $\tau$ appears with even exponent~$2$ in the sole defining relator $a^3\tau^2$, the assignment $\chi(a) = +1$, $\chi(\tau) = -1$ defines a group homomorphism $\chi\colon J_0\to\{\pm 1\}$, and $g^* := \chi(g) g^{-1}$ extends $\Z$-linearly to an involutive ring anti-automorphism $(\cdot)^*$ of $\Z[J_0]$ ($(x y)^* = y^* x^*$). For any matrix $A=(a_{i j})$ over $\Z[J_0]$, its signed transpose $A^\dagger := (a_{j i}^*)$ satisfies $(A B)^\dagger = B^\dagger A^\dagger$, $(I_2)^\dagger = I_2$, $\diag(u_1,u_2)^\dagger = \diag(u_1^*,u_2^*)$, and $E_{12}(\alpha)^\dagger = E_{21}(\alpha^*)$, $E_{21}(\alpha)^\dagger = E_{12}(\alpha^*)$, so $(\cdot)^\dagger$ is a group anti-automorphism of $\GL_2(\Z[J_0])$ mapping $E_2(\Z[J_0])$ onto $E_2(\Z[J_0])$.

This character does not extend to $K$. Indeed $a_i=b^iab^{-i}$ lies in $K$, and the defining relation gives $a_2^2=a_1^3=\tau^{-3}$. A sign character extending $\chi$ would give $1=-1$. Thus $J_0\ne K$. For another example, $b^{-1}ab$ is Britton reduced with first stable letter $b^{-1}$. In the normal form from Lemma~\ref{lem:bs-structure}(2), any element of $J_0$ containing stable letters has a reduced expression whose stable-letter sequence begins with $b$, since the alternating syllables prevent pinches. Conversion to the unique residue form preserves this sequence. Hence $b^{-1}ab\in K\setminus J_0$.

Now set $E = F(e_1,e_2)$ with $\psi(e_1) = \tau$ and $\psi(e_2) = a$, so $\delta = (1 - \tau,\,1 - a)$ and $R_0 := e_1^2 e_2^3\in\ker\psi$ ($\tau^2 a^3 = 1$ in $J_0$). Let $P_0 := \diag(1,\tau^{-1})\in\GE_2^\times(\Z[J_0])$. Compute $d^\dagger = \bigl((1+\tau^{-1})^*,\ (\tau a^{-1}-\tau)^*\bigr)$ using $\tau^* = -\tau^{-1}$ and $a^* = a^{-1}$:
\[
  d^\dagger = \bigl(1 - \tau,\ -a\tau^{-1} + \tau^{-1}\bigr)
  = \bigl(1 - \tau,\ (1 - a)\tau^{-1}\bigr)
  = \delta\,P_0.
\]
Next compute $P_0 m^\dagger$ for $m = (\tau - 1,\,-Y - Y^2 - Y^3)$ where $Y = \tau a \tau^{-1}$ satisfies $Y^* = (-\tau^{-1})^{-1} a^{-1} (-\tau^{-1}) = \tau a^{-1}\tau^{-1}$:
\begin{align*}
  P_0 m^\dagger
  &= \begin{pmatrix} (\tau - 1)^* \\ \tau^{-1}(-Y - Y^2 - Y^3)^* \end{pmatrix}\\
  &= \begin{pmatrix} -\tau^{-1} - 1 \\ -\tau^{-1}(\tau a^{-1}\tau^{-1} + \tau a^{-2}\tau^{-1} + \tau a^{-3}\tau^{-1}) \end{pmatrix}\\
  &= \begin{pmatrix} -(1 + \tau^{-1}) \\ -(a^{-1} + a^{-2} + a^{-3})\tau^{-1} \end{pmatrix}.
\end{align*}
Compare this with the right Fox derivative $D(R_0)$ of $R_0 = e_1^2 e_2^3$ ($\bar R_0 = \tau^2 a^3 = 1$):
\begin{align*}
  D_1(R_0) &= \tau a^3 + a^3 = (1 + \tau^{-1})\tau^{-1},\\
  D_2(R_0) &= a^2 + a + 1 = (a^{-1} + a^{-2} + a^{-3})a^3 = (a^{-1} + a^{-2} + a^{-3})\tau^{-2},
\end{align*}
so $P_0 m^\dagger = -D(R_0)\,\tau$. Consequently, for every group element $g\in J_0$ and $\epsilon\in\{\pm 1\}$, writing $g^* = \chi(g)g^{-1}$ and setting $s_g = \epsilon\chi(g)\in\{\pm 1\}$ and $k_g\in E$ with $\psi(k_g) = \tau g^{-1}$, we obtain
\begin{align*}
  P_0\,(I_2 + \epsilon d g m)^\dagger\,P_0^{-1}
  &= I_2 + \epsilon P_0 m^\dagger g^*(d^\dagger P_0^{-1})
   = I_2 - s_g\,D(R_0)\,\tau g^{-1}\,\delta\\
  &= N_{k_g^{-1} R_0^{s_g} k_g} \in E_2(\Z[J_0])
\end{align*}
by Lemma~\ref{lem:right-fox-lift}(1). Conjugating by $P_0\in\GE_2^\times(\Z[J_0])$ preserves $E_2(\Z[J_0])$ by~\eqref{eq:diag-norm}, and applying the involutive anti-automorphism $(\cdot)^\dagger$ gives $I_2 + \epsilon d g m\in E_2(\Z[J_0])$. Since $m d = 0$, taking products over signed monomials extends $I_2 + d\lambda m\in E_2(\Z[J_0])$ to all $\lambda\in\Z[J_0]$.

Finally, for the upper inclusion in~\eqref{eq:bs-coeff-sandwich}, suppose $\lambda = \sum_k \lambda_k b^k\in R = D[b^{\pm 1};\sigma]$ lies outside $D=\Z[K]$, and let $k\neq 0$ be its highest (or lowest) nonzero $b$-degree ($\lambda_k\in D\setminus\{0\}$). In $I_2 + d\lambda m = I_2 + \sum_r d\lambda_r\sigma^r(m)\,b^r$, the extreme $b^k$-coefficient ($k\neq 0$) is the outer product $d\,\bigl(\lambda_k\sigma^k(m)\bigr)$, which is nonzero because $d_1 = 1+\tau^{-1}\neq 0$, $\sigma^k(m_1) = \sigma^k(\tau-1)\neq 0$, and $D$ is a domain. By Corollary~\ref{cor:outer-completable}(2), membership in $\GE_2^\times(\Z[G])$ would force $L = D d_1 + D d_2$ to be principal, contradicting Lemma~\ref{lem:bs-structure}(3).
\end{proof}

\section{Verification and reproducibility}\label{sec:checks}

Table~\ref{tab:verification-checks} records finite checks, including tests designed to fail under a change of convention. For a word schedule, reduce by deleting adjacent inverse letters. Compare cyclic reductions up to rotation and inversion separately in each slot before each product. For Fox derivatives use the prefix before a positive occurrence and minus the prefix through a negative occurrence for the left rule. For the right rule use the suffix after a positive occurrence and minus the suffix starting with a negative occurrence.

In the first matrix test take $a,z$ to the respective matrices
$\left(\begin{smallmatrix}6&6\\0&6\end{smallmatrix}\right)$ and
$\left(\begin{smallmatrix}6&0\\1&6\end{smallmatrix}\right)$ over $\F_7$, and $b$ to the central Laurent variable. The two displayed matrices satisfy the braid relation and $za^2z=a^5$ by multiplication. In the dihedral tests use two reflections whose product has order $p$. For exact braid calculations put $x=aza$, $y=az$ and reduce using $x^2=y^3$ central, alternating the nonidentity residues modulo two and three. This is the amalgam presentation, with inverse substitutions $a=y^{-1}x$, $z=x^{-1}y^2$. The Baumslag--Solitar tests use the normal form of Section~\ref{subsec:bs-obstruction}.

\begin{table}[htbp]
\caption{Summary of deterministic finite checks executed in Python~3.12 standard library.}\label{tab:verification-checks}
{\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.3cm}>{\raggedright\arraybackslash}p{6.6cm}r@{}}
\toprule
Target result & Exact domain and finite verification scope & Instances \\
\midrule
Theorem~\ref{thm:trefoil-main}(1), (2), (4), (5) & For each sign, $28$ exchanges with a spare, $12$ completion runs and $50$ tests of the ambient automorphism and its inverse & $2$ signs \\
Proposition~\ref{prop:c49} and Remark~\ref{rem:inv-trefoil-14} & $25$-product path and simultaneous marking change, ordered $14$-product inverse path & $2$ paths \\
Theorem~\ref{thm:bs-main}(1), (3), (4) and Proposition~\ref{prop:bs-zero-controls} & $24$ base exchanges, $65$ pairwise exchanges, completion via the base, and the $6$- and $8$-product schedules with every one-line deletion or recipient change rejected & $28$ edits \\
Theorem~\ref{thm:trefoil-main}(3) Fox Jacobian & Exact left Fox matrices in $\Z[\SL_2(\F_7)\times\langle T\rangle]$ ($|\SL_2(\F_7)|=336$) across $B_\pm$, $\epsilon=\pm 1$, and $12$ conjugators, plus left-placement failure control & $288$ entries \\
Theorem~\ref{thm:bs-main}(2) Britton normal forms & Canonical HNN normal forms in $\Z[\BS(2,3)]$: $m d=0$, chain-rule variance $\partial^L\alpha(V_t)=\phi(x_t)c\,\partial^L r$, degree-$n$ column twists, twisted skew products~\eqref{eq:bs-extreme-term}, and $5$ mutation controls & $1020$ checks \\
Theorem~\ref{thm:twobridge-main} all-slope lifts & All coprime odd slopes $(p,q)$ with $3\le p<42$, $0<|q|<p$: $(d-1)$-prefix rotation, $[a,\beta]=[r,h]$, transitive prefix reflections, dihedral right Fox lifts, and $d$-shift / $g w$-order failures & $356$ slopes \\
Proposition~\ref{prop:trefoil-explicit-e2} & Exact normal-form ring $\Z[B_3]$: $106$ signed words ($|t|\le 3$), $12$-letter / $9$-run word $\texttt{ZZAAZAzazazz}$, $14$ uncompressed and $11$ grouped transvections with diagonal units, and $4$ mutation types & $106$ matrices \\
Corollary~\ref{cor:j0-companion} & Exact Britton ring $\Z[J_0]\le\Z[\BS(2,3)]$: character $\chi$, $d^\dagger=\delta P_0$, $P_0 m^\dagger=-D(\tau^2 a^3)\tau$, and $P_0(I_2+\epsilon d g m)^\dagger P_0^{-1} = N_{k_g^{-1} R_0^{s_g} k_g}$ & $424$ entries \\
\bottomrule
\end{tabular}}
\end{table}

With the cut moved by one letter, the rotation test fails for all $356$ slopes. Replacing $wg$ by $gw$ breaks the commutator test for $336$. For the trefoil matrix the $106$ tests use both signs of each of the $53$ freely reduced words of length at most three in $a,z$. The tests distinguish the prescribed order $u\bar t$ from $\bar t u$ in general. The transvection counts apply to the single indicated conjugator. The residual diagonal and its four-transvection factorization are checked separately.

The matrix tests check identities in particular rings. In particular, $\SL_2(\F_7)\times\Z$ still has an infinite cyclic factor, and the test in its group ring does not prove the domain obstruction. The infinite-family conclusions use the written arguments in Sections~\ref{sec:machinery}--\ref{sec:matrices}. All multiplication bounds count distinct-row products and make no minimality claim. Both balanced trivial-group questions remain open.

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}